\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,microtype}
\usepackage[hmargin=1.04in,vmargin=0.98in,headheight=14pt]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,shapes.misc}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\dd}{\mathrm d}
\newcommand{\ve}{\varepsilon}

\newcommand{\ip}[1]{\left\langle #1\right\rangle}
\newcommand{\ep}{\mathrm e}
\newcommand{\ii}{\mathrm i}
\newcommand{\id}{\mathbf 1}

\newcommand{\cH}{\mathcal H}

\newcommand{\Bell}{\operatorname{Bell}}
\newcommand{\HS}{\mathrm{HS}}
\definecolor{sea}{HTML}{147A78}
\definecolor{clay}{HTML}{B64927}
\hypersetup{pdftitle={Disk states and radial convergence for percolation on Riemann surfaces},pdfauthor={Yan Ru Pei},pdfkeywords={critical percolation, Riemann surfaces, operator product expansion, radial evolution, cluster connectivities}}
\title{\bfseries Disk states and radial convergence\\for percolation on Riemann surfaces}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\newcommand{\releaseDOI}{\\[2pt]\small\href{https://doi.org/10.5281/zenodo.25772370}{\nolinkurl{https://doi.org/10.5281/zenodo.25772370}}}
\date{December 2026\releaseDOI}
\begin{document}
\maketitle
\begin{abstract}
Consider the exact cluster partition of marked points in critical triangular site percolation on a closed Riemann surface. Move the points in one coordinate disk toward its center by a common dilation and rotation. We recover the normalized density at every positive separation from the coefficients of its expansion at infinite separation. The summation uses smooth cutoffs in the scaling exponent and converges with all fixed derivatives. We construct a Hilbert space for radial propagation in which the same sums converge in norm on each ordinary disk state. We also show that each successive genus detects a coefficient invisible to all exteriors of smaller genus. The examples give explicit exponents and use only ordinary marked points.
\end{abstract}

\section{What an exterior can see}

Draw a circle around four marked points. Outside the circle two connections that would be forced to meet in the plane may pass through a handle and stay apart. Can we see the effect of the handle from the way the four points fuse at the center? Do the coefficients at large separation recover the density when the points are still far apart? Which exteriors do we need to see all these coefficients? We give a summation formula and a strict hierarchy in genus.

\subsection{A disk inside a surface}

We use critical site percolation on triangular meshes and the intrinsic limit of \cite[Appendix A]{Surface}. Each marked point on a closed Riemann surface has a local holomorphic coordinate, its frame. For a partition $\Pi$ without singletons let $M(\Pi)$ be the density that two marks lie in the same open cluster if and only if they are in the same block. In flat lattice frames this is the limit of the probability divided by $\pi_\delta(1)$ per mark, where $\pi_\delta(1)$ is the one-arm probability to unit distance at mesh $\delta$. To use a frame $z$ in place of the flat frame $w$, multiply at that point by $|dw/dz|^x$, where $x=5/48$. We use the mesh limit throughout. The empty partition has density one.

Fix a coordinate $z$ containing the closed unit disk with room to spare. Put $m$ distinct points in the open disk, at
\[
 z_i=e^{-T+\ii\theta}w_i,\qquad |w_i|<1,\qquad T\ge0,
\]
and keep all other marks outside the closed disk. Use the $z$ frame at each moving mark and fixed frames at the other marks. Set $F(T,\theta)=e^{-mxT}M(\Pi)$. A block may meet both sides of the circle.

By \cite[Proposition 4.1]{Surface}, $F$ has asymptotic terms
$c_{\rho\ell j}T^j e^{-\rho T+\ii\ell\theta}$ with $\Re\rho\ge0$, $\ell\in\Z$ and $j$ a nonnegative integer. Through each real cutoff $L$ the list is finite and the remainder is $O(e^{-(L+\eta_L)T})$ for some $\eta_L>0$, uniformly in $\theta$. A constant shift of depth gives the convention above. An expansion to every finite order would still allow the addition of $e^{-T^2}$. Our first result excludes this ambiguity for the disk experiment.

\begin{theorem}[Reconstruction on a surface]\label{thm:scalar}
Every exponent $\rho$ with a nonzero coefficient in $F$ is real. There are universal smooth functions $m_N$ with values in $[0,1]$, equal to one on $[0,\lfloor N/\log^2 N\rfloor-2]$ and zero from $2N$ onward, such that
\[
 F(T,\theta)=\sum_{\rho,\ell,j} c_{\rho\ell j}e^{\ii\ell\theta}
 (-\partial_\rho)^j\big[e^{-\rho T}m_N(\rho)\big]
 + O\big(e^{-cN/\log N}\big).
\]
The formula holds for all sufficiently large integers $N$, locally uniformly on $T\ge0$ and on the twist circle, with every fixed derivative in these variables. Here $c>0$ may depend on the configuration and the compact interval. The functions are given in \eqref{windows:multiplier}.
\end{theorem}

Each sum is finite. Differentiating the entire bracket matters for terms involving powers of $T$. The error bound gives absolute summability after grouping into differences of successive dyadic sums. Convergence with a sharp cutoff in $\rho$ is a separate question.

\subsection{Radial evolution}

Cut two closed surfaces $U,V$ along unit coordinate disks, with coordinates $y,z$ respectively. Leave a neighborhood of each closed disk free of ordinary marks and extend the chart there. On each side allow private blocks of at least two marks and $r$ numbered shared blocks of at least one mark each. Identify equally numbered blocks, keeping all resulting blocks distinct. Given $X=(U,a,u)$ and $Y=(V,b,v)$ with positive offsets and angles modulo $2\pi$, let $K(X,Y)$ be the density after gluing by
\[
 zy=e^{-a-b+\ii(u+v)} .
\]
Set it to zero for mismatched counts. A disk row uses the sphere with $y=1/w$ at infinity and all its points $w_i$ in the open unit disk, measured in $w$ frames. With this choice $K(X,Y)=F(a+b,u+v)$.

Theorem~\ref{flow:realization} represents this pairing by vectors $i(X)$ and continuous functionals $f(Y)$ in a Hilbert space. Increasing $a$ by $t$ acts by a strongly continuous semigroup $S(t)$, trace class for $t>0$. Changing $u$ acts by rotations $R(\theta)$. Write $P_{\rho\ell}$ for the joint finite-dimensional spectral projections on which the action has the form $e^{-\rho t+\ii\ell\theta}\exp(-tN_{\rho\ell})$, with $N_{\rho\ell}$ nilpotent. No completeness of these projections is assumed.

\begin{theorem}[Norm convergence on disk rows]\label{thm:norm}
The realization can be chosen so that, for every ordinary disk row with $a>0$ and $u=0$, the vector $\xi=i(X)$ has only real active orders $\rho$ and
\[
 S(t)R(\theta)\xi=
 \sum_{\rho,\ell,j} e^{\ii\ell\theta}
 \frac{(-N_{\rho\ell})^j P_{\rho\ell}\xi}{j!}
 (-\partial_\rho)^j\big[e^{-\rho t}m_N(\rho)\big]
 +O_{\cH}\big(e^{-cN/\log N}\big).
\]
The sum is over active blocks only. Here active means $P_{\rho\ell}\xi\ne0$. The estimate holds locally uniformly for $t\ge0$, for all twists and every fixed derivative, for any shared count $r$.
\end{theorem}

Convergence on these particular vectors does not by itself give convergence on their closed span. A disk can also fail to detect a nonzero part of the spectrum if used as a test on the other side of the cut.

\subsection{Genus detected by ordinary marks}

\begin{theorem}[A strict increase in rank]\label{thm:genus}
Fix $g\ge1$ and put $\alpha=((8g)^2-1)/12$. Use disk rows with $2g$ private blocks and no shared names. There is an unmarked exterior $Y_g$ of genus $g$ such that for every finite $L\ge\alpha$ one can form a finite real linear combination of these rows whose scalar coefficients through real order $L$ vanish on every exterior of genus less than $g$. On $Y_g$ the same combination has zero coefficients below order $\alpha$ and strictly positive coefficient at $(\rho,\ell,j)=(\alpha,0,0)$.

In the Hilbert realization there is a nonzero rotation-invariant vector $v_g$ in the closed span of these disk rows satisfying $S(t)v_g=e^{-\alpha t}v_g$. All lower-genus columns kill $v_g$ at every depth, and $Y_g$ detects it.
\end{theorem}

We count the genus of the connected component carrying the rim. The first three orders are $21/4$, $85/4$ and $575/12$. At each indicated order the coefficient matrix has finite rank. Its new column lies outside the span of all the earlier columns, even allowing arbitrarily many exterior marks. The separating combination can depend on $L$. We make no claim of minimality of the orders.

\subsection{How the argument works}

Gandolfi \cite[Sections 14.1 and 14.3]{Gand} gives absolute sewing in orthogonal coordinates on planar trees, and already obtains the numerical orders above from planar states with extra separators. The genus test here compares the same ordinary rows against \emph{all} lower-genus columns. To force a pair of paths to use a handle, we penalize the mass of their clusters in narrow neighborhoods of chosen chords. The penalty tends to infinity only after taking the mesh limit. Finite rank at each cutoff converts the resulting test back into finitely many ordinary rows. Section~\ref{sec:handles} carries this out in the representation of Section~\ref{sec:flow}.

The exterior of the disk may change the verdict on a connection inside it. Section~\ref{sec:observer} replaces that exterior by measurements in an annulus and tables of connection probabilities. Section~\ref{sec:kernel} estimates a canonical disk problem using the analytic methods of \cite[Sections 4--6 and 8]{Sphere}. The percolation inputs here come from triangular sites. Section~\ref{sec:cut} makes the estimates proportional to the probability of the measured event. This lets us sum over arbitrarily fine observations and pass to the Hilbert norm. Section~\ref{sec:windows} reconstructs the scalar and the vector by a common family of multipliers, building on \cite{Radial,Sphere}. The positive-width coordinate expansion of \cite[Theorem 1.4]{Surface} uses different summands.
\section{A Hilbert space for one circle}\label{sec:flow}

What information must a row pass to the column? At positive separation
we can record which clusters traverse a thin annulus, how they join on
the row side and which marks they carry. The width available for this
record depends on the separation. We keep a sequence of widths and
use just one of them as input to each positive shift. This gives a
compact operator estimate at every positive time. Continuity at zero
will require a second choice of norm.

Write $X[t,\phi]=(U,a+t,u+\phi)$ and use the same convention for
columns. Give each ordinary mark a closed disk of radius $l_i$ in its
frame, choosing the disks disjoint with some room and clear of the
sewing disk. For a sufficiently large absolute $C_0$ put
\[
 D_U=C_0^{\#\mathrm{marks}}\prod_i l_i^{-x}
\]
and define $D_V$ likewise. We include the empty list. A private block
contains at least two marks and each of the $r$ shared names occurs
at least once on each side of a matching pair. We allow disconnected
surfaces as in \cite[Section~4.1]{Surface}.

\begin{theorem}[Realization of the pairing]\label{flow:realization}
Fix $0<c<x$. There is a separable complex Hilbert space $\cH$, an
orthogonal sum over $r\ge0$, with densely spanning rows $i(X)$ and
separating continuous linear functionals $f(Y)$ such that
\[
 f(Y)i(X)=K(X,Y),\qquad i(X[t,\phi])=S(t)R(\phi)i(X).
\]
Here $S$ is a strongly continuous contraction semigroup for $t\ge0$,
$S(0)=I$, and $R$ a commuting strongly continuous unitary circle
action. On the full sum $S(t)$ is trace class and trace-norm
continuous for $t>0$. Both actions fix a common vacuum line, and
$\|S(t)\|\le e^{-ct}$ on its orthogonal complement. We have
$\|i(X)\|\le C_cD_U$ and $\|f(Y)\|\le C_{c,\epsilon}D_V$ for
$b\ge\epsilon>0$, with the row bound valid for every $a>0$.

For any $h>0$ the nonzero generalized eigenspaces of $S(h)$ split
into finite-dimensional blocks with actions
\begin{equation}\label{flow:blocks}
 S(t)R(\phi)|_{\rho,\ell}
   =e^{-\rho t+\ii\ell\phi}\exp(-tN_{\rho\ell}),
 \qquad \ell\in\Z,\quad N_{\rho\ell}\ \text{nilpotent}.
\end{equation}
Group equal pairs $(\rho,\ell)$ and denote the corresponding
projections by $P_{\rho\ell}$. The blocks are independent of $h$.
Apart from the vacuum $(0,0)$ they have $\Re\rho\ge x$.
For every $L\ge0$, some $\eta_L>0$ gives, in operator norm as
$t\to\infty$ and uniformly in $\phi$,
\begin{equation}\label{flow:finite}
 S(t)R(\phi)=
 \sum_{\substack{(\rho,\ell)\\ \Re\rho\le L}}
 e^{-\rho t+\ii\ell\phi}\exp(-tN_{\rho\ell})P_{\rho\ell}
 +O_L(e^{-(L+\eta_L)t}).
\end{equation}
The sum is finite. These are precisely the exponents and spins
detected in the translated matrix of \cite[Proposition~4.1]{Surface}
for one circle. At each pair the coefficient of polynomial degree
zero has rank $\dim\operatorname{ran}P_{\rho\ell}$, and the maximal
degree is the largest $j$ with $N_{\rho\ell}^j\ne0$.
\end{theorem}

A single entry can miss a block. Even the operator estimate
\eqref{flow:finite} allows a remainder smaller than every exponential.
The passage to convergent radial sums on disk rows will use the way
the Hilbert norm is constructed.

\subsection{Reading a row at several radii}

In this section we call the row coordinate $z$ and the column
coordinate $y$, interchanging the letters from the introduction.

Let $g=(s,\psi)$ range over $G=\R\times(\R/2\pi\Z)$. Introduce a
plane coordinate $\zeta$ in the collar, using
\[
 \begin{aligned}
 p&=e^{s-a+\ii(\psi+u)},&\qquad \zeta&=p/z\quad\text{on the row},\\
 q&=e^{s+b+\ii(\psi-v)},&\qquad \zeta&=qy\quad\text{on the column}.
 \end{aligned}
\]
Keep the row inside the circle of radius $|p|$ and the column
outside that of radius $|q|$, inserting the planar annulus between
them. The quotient $p/q$ is the plumbing parameter. The reading
circle $|\zeta|=e^s$ lies strictly between the two rims.

On a finite list of such data, approximate each physical row $(U,p)$
once. Use the construction of \cite[Lemma~2.1]{Surface} on small
collars of the rims and on disjoint mark disks. Choose a common
scale and phase of the triangular grid, make the cuts on simple
lattice cycles approaching the rims, and extend the grid beyond
each row as far as any of its readings requires. In particular two
readings of the same physical row use identical growing regions up
to the smaller radius. They may overlap. Do the same for the
columns. Each prescribed closed pairing converges to $K(X,Y)$,
taking mesh to zero before removing the chart error. All margins
are positive on the finite list. We divide by $\pi_\delta(1)$
at each mark and use the frame factors of
\cite[Theorem~A.1]{Surface}.

For a sphere row with rim coordinate $z=1/w$ and marks $w_i$ in
the open unit disk, take the planar grid itself on the growing
region. Round the sites at $pw_i$ and include $|p|^x$ per mark
in the $w$ frames. This realization already has the prescribed
collar. In units of $e^{s+\ii\psi}$ the marks of $X[t,\phi]$ are
$e^{-a-t+\ii(u+\phi)}w_i$. With the one-arm normalizer at unit
distance in these new units the remaining frame factor tends to
$e^{-mx(a+t)}$ for $m$ marks, by the center ratio
\cite[Lemma~A.4]{Surface}. We retain this choice throughout.

\paragraph{Records.}
For $l\ge1$ put $d_l=2^{-l}$ and take the band of sites with
\[
 s+d_l<\log|\zeta|\le s+2d_l .
\]
We recall the record in the proof of
\cite[Proposition~4.1]{Surface}. Conditioning on a middle band and
counting transmitting components are also central to Gandolfi's
planar nuclearity argument \cite[Lemma~5.4 and Theorem~5.5]{Gand}.
For the nuclear semigroup on planar records with parity see \cite[Theorems 9.1, 12.4 and 14.1]{Gand}. For planar tree sewing see \cite[Section~14.1]{Gand}. Here we need
one norm for rows of arbitrary genus and all shared counts.

Keep the entire band configuration $W$. Call its open components
touching both frontiers transmitting, taking frontier sites to be
those adjacent to the neighboring region. Keep their partition
by connections through the processed region, including the band.
A component meeting only the outer frontier has no link to the
past. Flag classes carrying marks, group flagged classes according
to the required blocks, and indicate the shared groups in order.
For $k$ transmitting components the number of records over $W$,
summed over $r$, is at most
\[
 \Bell(k)^2\,2^k\sum_{r=0}^k(k)_r ,
\]
where $(k)_r$ is a falling factorial. Give $W$ its product law and
the records over it counting measure. The resulting measure
$\mu_{g,l}$ has mass at most $M_l\ge1$ for sufficiently fine mesh
at each fixed radius. Indeed the crossing estimate in
\cite[Section~4.1]{Surface}, following Aizenman
\cite[Section~3]{Aiz}, bounds the tail of $k$ by
$C_l' e^{-c_l' k^2}$ independently of scale. The logarithm of the
record count grows at most as $O((k+1)\log(k+2))$.

As sites are added, merge actual connections and reject a merger
of distinct demands. Before forgetting classes which leave the
frontier, check that each disappearing marked class completes a
whole private demand. Impose the same rule in the initial region.
A lost class can never acquire a new connection. Thus the final
test can simply join the remaining record to the entire column
and check the partition, with zero for unequal shared counts.
Compare the transfer rules of Jacobsen and Saleur
\cite[Appendix~A.1]{JS}. These tests retain arbitrary past joins.
In particular the record requires no planarity of the partition.

Write $J_{g,l}(X)$ for the density of the surviving record
relative to $\mu_{g,l}$, with the row normalization. Pointwise it
is bounded by $D_U$ after increasing $C_0$ once. Each mark must
send an arm to a fixed fraction of its disk radius, even for a
completed private block. The disks are independent of each other
and of $W$, so the center ratio gives the bound eventually on
every finite list. When $2d_l<b$, average the final test over the
remaining gap and the column, with the column normalization. The
same arm argument bounds this function of the record by $D_V$.

\paragraph{Estimates on finite lists.}
Choose $w_l>0$ with $\sum_l w_l^2 M_l\le1$. At finite mesh use
the Gram form of the vectors
\begin{equation}\label{flow:records}
 \bigl(w_l J_{g,l}(X)\bigr)_{l\in\Lambda}
 \in\bigoplus_{l\in\Lambda}L^2(\mu_{g,l}),
\end{equation}
for a finite set $\Lambda$ of widths. Denote its seminorm by $n_g$,
using the same notation for the limit below. Thus $n_g(X)\le D_U$,
and the squared norm from indices $l>j$ is at most
$D_U^2\sum_{l>j}w_l^2 M_l$. For $\xi$ a finite linear combination
of rows, pair the $l$th density with the column test. This gives
the normalized lattice pairing exactly. Cauchy--Schwarz gives in
the limit
\begin{equation}\label{flow:column}
 |K(\xi,Y)|\le C_lD_V n_g(\xi),\qquad
 C_l=\sqrt{M_l}/w_l,\qquad 2d_l<b .
\end{equation}

Write $T(t)$ for the formal shift in row length and $A(\phi)$ for
the formal angle shift. For $t>0$ compare $X$ at $g'=(s-t,\psi)$
with $T(t)X$ at $g$. Their physical rows coincide, since $p$ is
unchanged. Choose $l$ with $2d_l<t$. From this source band process
the gap and then a target band, separately for each target width.
Given the target configuration the kernel for a particular output
record is the probability over the gap of that output. It is at
most one relative to the target measure. Consequently the squared
Hilbert--Schmidt norm to the weighted sum of targets is at most
$M_l\sum_{j\in\Lambda}w_j^2M_j\le M_l$. Selecting the source
component costs $1/w_l$. In particular for any finite list $\xi_i$,
\begin{equation}\label{flow:gram}
 \sum_i n_g(T(t)\xi_i)^2
 \le C_l^2\big\|[\ip{\xi_i,\xi_j}_{g'}]_{ij}\big\|_{\rm op}.
\end{equation}
Indeed compose with the map taking the standard basis to the
source vectors. For angles, the physical rows at the same radius
give $n_g(A(\phi)\xi)=n_{(s,\psi+\phi)}(\xi)$.

Take a cluster point of the Gram entries for all $g$ and rows
in the product of their bounded closed disks. Direct the choices
by increasing finite lists of parameters, comparisons and widths,
and by errors tending to zero in the prescribed scalar pairings.
Use the same finite set of widths throughout each list and set
unspecified entries temporarily to zero. The common grid above
realizes any such finite set of requirements. Positivity,
\eqref{flow:column}, \eqref{flow:gram} and the rotation equalities
pass to the limit. In particular \eqref{flow:gram} on one vector
gives a bounded map between the seminorm completions after removal
of null spaces. Applied there to finite orthonormal lists by
density, it gives Hilbert--Schmidt norm at most $C_l$.

\subsection{Removing the choice of reading circle}

For each $g$ divide the seminorm completion further by the closed
common kernel of all columns. The shifts descend since
\[
 K(T(t)A(\phi)\xi,Y)=K(\xi,Y[t,\phi]).
\]
This identity extends by continuity, and we can lift orthogonally
at the source and project at the target. The Hilbert--Schmidt
bound persists and the rotations are isometries by their inverses.
The algebraic row span modulo the common null space of $K$ now
embeds densely at every $g$. Denote it by $E$. On any finite
subspace of $E$ the induced metric matrices $B_g$ lie in a compact
subset of the positive definite cone. The costs bound them above
on a basis. Finitely many separating columns and
\eqref{flow:column} bound them below.

We need an average of these metrics which preserves the
Hilbert--Schmidt estimates even though the source and target
circles differ. Fix a translation-invariant mean $M$ on all
bounded functions of $G$. Indeed for any finite list of generators
average over the images with multiplicity of an integer box of
side $n$ in those generators. Translation by a listed generator
changes the average of a function bounded by one by at most $2/n$.
Take a weak-star cluster point as the list increases and
$n\to\infty$.

\begin{lemma}\label{flow:metric}
For a family $B_g$ as above there is a unique positive definite
matrix $\overline B$ satisfying
\[
 M_g\log(\overline B^{-1/2}B_g\overline B^{-1/2})=0.
\]
If a fixed linear map has operator norm at most $C$ between two
such families of metrics at each $g$, it has the same bound between
their means. The same holds for the Hilbert--Schmidt norm.
\end{lemma}

This is the Karcher mean. For its order and compression properties
see \cite[Theorems~6.3--6.4]{FlowPalfia}, and for the tensor
identity for finite weighted means see \cite[Lemma~2.1]{FlowSeo}.
We give the argument to keep track of the common averaging variable.

\begin{proof}
Minimize $M_g\operatorname{Tr}\log^2(P^{-1/2}B_gP^{-1/2})$ over
positive definite $P$. The uniform upper and lower bounds on $B_g$
give coercivity as an extreme eigenvalue of $P$ tends to infinity
or zero. Continuity on compact subsets is uniform in $g$. A change
of basis transforms the normalized relative matrices by a common
unitary conjugation. In coordinates making a minimizer $I$,
differentiate along $P=e^{tH}$ for Hermitian $H$. The derivative
at zero is $-2\operatorname{Tr}(H M_g\log B_g)$ by differentiation
under the trace, uniform on the compact family. This gives the
equation, which is covariant under change of basis.

Suppose $T^* B_g T\le C^2 A_g$ and choose coordinates making both
candidate means identities. Put $m=\|T\|>0$, omitting the zero map,
and $Z=T/m$. For $\delta>0$ we have
\begin{align*}
 Z^*(\log B_g)Z+(\log\delta)(I-Z^*Z)
 &\le\log\bigl(Z^*B_g Z+\delta(I-Z^*Z)\bigr)\\
 &\le\log\bigl((C/m)^2 A_g+\delta I\bigr).
\end{align*}
The first inequality is the isometry case of Jensen's operator
inequality \cite[Theorem~2.1]{FlowHansen}, using the map
$v\mapsto (Zv,(I-Z^*Z)^{1/2}v)$ and $B_g\oplus\delta I$.
Indeed integrate the formula
\[
 \log B=\int_0^\infty
 \big((1+v)^{-1}I-(B+vI)^{-1}\big)\,\dd v .
\]
Compression of the inverse dominates the inverse of the compression
by the Schur complement, and inversion reverses order, giving both
inequalities. Take the entry at a unit vector on which $Z$ attains
norm one. Its averaged left side vanishes. Letting $\delta$ decrease
to zero gives $0\le 2\log(C/m)$, hence $m\le C$. Applying this
comparison to the identity in both directions gives uniqueness.

In coordinates with identity means, the logarithm of a dual
metric is minus the transpose of the original logarithm. The
logarithm of a tensor product is the sum of the logarithms acting
on their respective factors. Thus the mean respects duals and
tensor products taken at the same $g$. View $T$ as a vector in the tensor
product of the target with the source dual. The operator comparison
from the constant scalar line to this vector gives the asserted
Hilbert--Schmidt comparison.
\end{proof}

Take the mean on each finite subspace $F$ of $E$. For $F\subset F'$
the inclusion is an isometry at every $g$ and hence a contraction
on means. The restrictions of the larger means therefore decrease
to a limiting form. Every uniform bound for a fixed vector or
functional survives, by applying Lemma~\ref{flow:metric} to maps
from or to the scalar line. The separating columns thus keep the
limit positive definite.

To transport \eqref{flow:gram}, use source $F'\supset F$ and target
$F'+T(t)F'$. The source metric at $(s-t,\psi)$ has the same mean as
at $(s,\psi)$ by translation invariance. Apply the Hilbert--Schmidt
comparison, then restrict the source to $F$ with its induced metric
and the target to $T(t)F$ with its induced metric. The bound $C_l$
persists. Both metrics converge on these fixed spaces as $F'$
increases, since both enlargements are cofinal. Taking all $F$
gives the bound on the completion. Apply the operator comparison in
both directions for rotations. Distinct shared counts are orthogonal
throughout. The record retains $r$, columns test one sector at a
time, and finite direct sums of sector subspaces are cofinal for
averaging. The equation in Lemma~\ref{flow:metric} preserves these
direct sums.

Complete and again divide by the common kernel of the columns.
Call the resulting space $\cH_0$, with maps $i_0,f_0,S_0,R_0$.
For $t>0$ the semigroup law and commutation with rotations hold
by density, as they do on $E$.
In particular
\begin{equation}\label{flow:first}
 \|i_0(\xi)\|_0\le\sup_g n_g(\xi),\qquad
 \sup_{t\ge\epsilon}\|S_0(t)\|_{\HS}<\infty
 \quad(\epsilon>0).
\end{equation}
In the first inequality $\xi$ denotes any formal row combination.
The second follows by choosing $2d_l<\epsilon$. This estimate
deteriorates as $\epsilon$ decreases.

\subsection{Finite spectral blocks and the vacuum}

The pairings are continuous in the shifts at every positive
clearance by smooth interpolation on collars and
\cite[Proposition~A.8]{Surface}. Since the rows span densely and
the columns span a dense subspace of the Hilbert dual,
\eqref{flow:first} gives weak operator continuity for $S_0$ at
positive times. For $R_0$ the same argument and unitarity give
strong continuity. Inserting fixed positive times on both sides of
a variable positive time gives trace class and trace-norm continuity.
Indeed approximate the two outside factors in Hilbert--Schmidt
norm by finite-rank maps and use the uniform bound in the middle.
The space is separable. Each $S_0(1/n)$ has separable range closure
and every row lies in one such range by shortening its offset.

We give the spectral argument for $\cH_0$ and will use it again in
$\cH$. For fixed $h>0$ the nonzero generalized eigenspaces of the
compact operator $S_0(h)$ are finite dimensional and invariant
under both actions. On each, $S_0(t)$ is invertible, first for
$0<t<h$ by factoring $S_0(h)$ and then by subdivision. Continuity
at $h$ gives continuity at zero there. The restricted semigroup
is a matrix exponential. Indeed its integral over a sufficiently
short initial interval is invertible, and multiplying by this
integral makes the semigroup differentiable by translation of
the interval. The semigroup law gives the constant-coefficient
differential equation. Split by circle characters and then by the
generalized eigenspaces of the generator to obtain
\eqref{flow:blocks}. Each such space lies in a nonzero generalized
eigenspace at every other $h$, so splitting there recovers the same
blocks. The projections are obtained by first taking the Riesz
projections for $S_0(h)$ and then splitting on their ranges.
They commute with both actions.

Remove the generalized eigenspaces for $|\lambda|\ge e^{-Lh}$.
On the complementary invariant space the spectral radius is
strictly smaller than $e^{-Lh}$. Write $t=nh+v$, $h\le v\le2h$,
and use the spectral radius formula on the powers and
\eqref{flow:first} on the residual time. This proves
\eqref{flow:finite} for the first space. Unitarity gives uniformity
in the angle.

Projection of the rows onto any finite sum of blocks spans it,
and the columns separate it. In fact the rows and columns with
offset $\log 2$ and angle zero already suffice. For a finite
spanning list shift all rows by a common large $H$ and replace
each rim coordinate $z$ by
$e^{a+H-\log 2-\ii u}z$. The resulting unit disk is smaller,
and using offset $\log 2$ and angle zero now gives the shifted
pairings. Separation identifies the rows, and the time shift
is invertible on the finite sum. The same argument for a finite
separating list of columns uses $y$ and $b,v$ in place of $z$
and $a,u$. These are exactly the tests with plumbing parameter
$\tfrac14 e^{-t+\ii\phi}$ in \cite[Proposition~4.1]{Surface}.

Thus the matrix of the coefficient of degree zero at $(\rho,\ell)$
factors through a surjection onto the block followed by an
injection, giving its rank. The highest nonzero power of the
nilpotent is detected by the same tests. Uniqueness of finite
exponential-polynomial asymptotics identifies the lists. Indeed
one can take angular Fourier coefficients, then isolate the least
real order and highest degree there. The remaining finite sum of
distinct oscillations cannot tend to zero unless all coefficients
vanish, by averaging against each frequency.

By \cite[Theorem~1.2]{Surface} for one edge the pairing tends to
the capped product with error $O(e^{-xt})$ for each pair. This
product is zero for $r>0$, and for $r=0$ is the product of the two
separate densities. It has rank one over all sectors, since empty
lists have mass one. Consequently there is a simple vacuum at
$(0,0)$ and no other block below $x$. Write $P$ for its projection
on $\cH_0$. Both actions fix its range and commute with $P$.
For $c<c'<x$ the expansion through $c'$ gives
\begin{equation}\label{flow:gap}
 \|S_0(t)(I-P)\|\le C e^{-c't}\qquad(t\ge1).
\end{equation}

\subsection{Continuity down to zero}

Identify $E$ with its image in $\cH_0$. Use the orbit norm
\begin{equation}\label{flow:orbit}
 \|\xi\|_*^2=\|P\xi\|_0^2+
 \int_0^\infty e^{2cs}\|S_0(s)(I-P)\xi\|_0^2\,\dd s
 \qquad(\xi\in E).
\end{equation}
For a row, $S_0(s)i_0(X)$ has norm at most $D_U$ independently of
$s>0$, since only the offset changes. Near zero use this bound and
$\|Pi_0(X)\|_0\le\|P\|D_U$. Use \eqref{flow:gap} for the tail. Hence the norm
is finite and bounded on each row by $C_cD_U$. If it vanishes,
continuity gives $S_0(s)\xi=0$ for all $s>0$. Taking $s$ down to
zero in each scalar pairing gives $\xi=0$.

The formal shift $T(t)$ preserves the first component of
\eqref{flow:orbit} and acts by translation on the second.
Changing variables to $s+t$ bounds the second component in norm
by $e^{-ct}$ times its original norm. Rotations are isometries.
The actions extend to the completion $\widetilde{\cH}$ and are
strongly continuous there. Indeed on $E$ use dominated convergence
in \eqref{flow:orbit}, with the row bounds near zero and
\eqref{flow:gap} at infinity, then use contractivity.
This completion embeds isometrically in the sum of the vacuum
line and a weighted $L^2$ space with values in $\cH_0$, so it is
separable. The projection onto the first component preserves the
completion, being the operator-norm limit of the translations as
$t\to\infty$.

For $\epsilon>0$ the shift $T(\epsilon)$ extends to bounded maps
in both directions,
\begin{equation}\label{flow:bridges}
 B_\epsilon:\widetilde{\cH}\longrightarrow\cH_0,\qquad
 C_\epsilon:\cH_0\longrightarrow\widetilde{\cH}.
\end{equation}
For $B_\epsilon$ factor
\[
 S_0(\epsilon)(I-P)\xi
 =S_0(\epsilon-s)S_0(s)(I-P)\xi
 \qquad (\epsilon/3\le s\le2\epsilon/3).
\]
Bound the first factor by \eqref{flow:first}, square and integrate
on this interval. The vacuum term is immediate. For $C_\epsilon$
insert $S_0(\epsilon)\xi$ into \eqref{flow:orbit}. Use
\eqref{flow:first} on $s+\epsilon$ for $s\le1$ and
\eqref{flow:gap} thereafter. For $t>2\epsilon$ the shift on
$\widetilde{\cH}$ is therefore
$C_\epsilon S_0(t-2\epsilon)B_\epsilon$, giving trace class and
trace-norm continuity. Each column is continuous as well. For
$b>\epsilon$ it acts as $f_0(V,b-\epsilon,v) B_\epsilon$.
Choosing $\epsilon$ smaller than half a prescribed lower bound
on $b$ gives the stated uniform column cost by
\eqref{flow:column}.

Divide $\widetilde{\cH}$ by the common kernel of the columns to
obtain $\cH$. Both actions and the orthogonal vacuum projection
preserve the kernel, the latter by the operator-norm limit.
The vacuum survives by its nonzero scalar pairing. Orthogonal
lifting and projection give all the claimed bounds on the quotient,
including the contraction by $e^{-ct}$ off the vacuum. We also
write $C_\epsilon$ for the map in \eqref{flow:bridges} followed
by this quotient. In particular
\begin{equation}\label{flow:shorten}
 i(U,a,u)=C_\epsilon i_0(U,a-\epsilon,u)
 \qquad(0<\epsilon<a).
\end{equation}
The finite spectral argument above now applies to $\cH$, with
the same scalar pairings. This proves Theorem~\ref{flow:realization}.

\subsection{Two sums at positive width}

For clarity we record what trace class alone gives. At $t>0$,
\begin{equation}\label{flow:trace}
 \operatorname{Tr}(S(t)R(\phi))
   =\sum_{\rho,\ell}
     (\dim\operatorname{ran}P_{\rho\ell})\,e^{-\rho t+\ii\ell\phi}
\end{equation}
with absolute convergence. Indeed put $A=S(t/2)R(\phi/2)$,
choosing either half-angle. On each angular sector $A$ is a
scalar multiple of $S(t/2)$, and each nonzero generalized
eigenspace of $A$ splits into finitely many characters by rotation
invariance. Thus its nonzero eigenvalues with multiplicities are
given by \eqref{flow:blocks}. Approximate $A$ by finite orthogonal
compressions converging in trace norm. Their eigenvalues in
decreasing modulus satisfy $|\lambda_j|\le\|A\|_1/j$, by unitary
triangularization and the bound on the sum of absolute diagonal
entries by the trace norm $\|\cdot\|_1$. The squared tails are
uniformly summable. Away from zero the eigenvalues converge with
multiplicity by the resolvent projections on isolating circles.
Taking traces of the squares gives \eqref{flow:trace}.

There is also an absolutely convergent angular Fourier series in
trace norm. Write $Q_\ell$ for the orthogonal character projections
of $R$, which sum strongly to $I$ by Fej\'er approximation. Then
\[
 \sum_\ell\|S(t)Q_\ell\|_1
 \le\sum_\ell\|S(t/2)Q_\ell\|_{\HS}^2
 =\|S(t/2)\|_{\HS}^2 .
\]
Taking powers gives, for each integer $n\ge1$,
\[
 \sum_\ell\|S(t)Q_\ell\|_1^{1/n}
 \le\sum_\ell\|S(t/n)Q_\ell\|_1<\infty .
\]
These bounds are uniform for $t$ bounded below by a positive
constant, by contractivity. The angular series keeps the entire
operator in each spin, including any part invisible in the trace.
The trace identity gives no radial synthesis of a general row.
\section{What a surface of smaller genus misses}\label{sec:handles}

Four points in cyclic order illustrate the difficulty in
Theorem~\ref{thm:genus}. Even on the sphere, two distinct clusters
can join opposite pairs. One path can go around an endpoint of the
other. Suppose, however, that each path avoids the straight segment
between the endpoints of the other path. Closing the paths with
their own segments gives two cycles with odd intersection, which
is impossible on the sphere. We will impose this avoidance by
penalizing cluster mass near the segments. The essential step is
to recover the effect of the penalty from ordinary exact partitions
simultaneously on all exteriors.

Fix $g\ge1$ and write
\[
 n=2g,\qquad m=2n,\qquad j=2m,\qquad \alpha=(j^2-1)/12 .
\]
There will be $n$ pairs, $m$ seeds and $j$ alternating arms.
Throughout this section the rows have $n$ private blocks of
at least two marks each and no shared names. Genus refers to the
component carrying the rim. Other components only multiply the
test by a scalar, possibly zero.

Gandolfi's planar neutral separators already give this value of
$\alpha$ and a spin-zero spectral projection with a positive test,
by taking $k=2g-1$ in \cite[\S14.3, Lemma~14.2 and
Corollary~14.3]{Gand}. Here the test distinguishes exteriors by
genus. We will need the upper bound at this order for every ordinary
exterior to produce an eigenvector in the full space.

\subsection{A penalty made from ordinary marks}

In the $w$ disk put $m$ equally spaced seeds at radius $1/3$.
Pair opposite seeds into $n$ private blocks and let $I_i$ be the
diameter joining pair $i$. For each $i$ set
\[
 D_i=\bigcup_{l\ne i}\{w:\operatorname{dist}(w,I_l)<4\ve\}.
\]
Choose $\ve>0$ sufficiently small, depending on $g$. The closures
lie inside the unit disk, and $\overline D_i$ misses both seeds
of pair $i$. The bands at distances $[\ve,2\ve]$ from any $I_l$
have a little room to spare away from \emph{all} the seeds.
The $D_i$ may overlap.

Write $s=e^{-T}$, so that $z=se^{i\theta}w$ in the column chart.
Let $Y$ be any exterior with no shared names. On the exact partition
event $E$ for these pairs and the exterior marks let $C_i$ be
the global open cluster of pair $i$. On a triangular grid of mesh
$\kappa$ in the $w$ coordinate put
\[
 M=\frac{1}{\pi_\kappa(1)}
       \sum_{i=1}^n\int_{D_i}\id_{\{[w]_\kappa\in C_i\}}\,\dd^2w ,
\]
where $[w]_\kappa$ is the nearest site and $\pi_\kappa(r)$ is the
probability of an open arm from one site to distance $r$.
For $\lambda\ge0$ let $G_\lambda(T,\theta,Y)$ be the limiting
normalized expectation of $\id_E e^{-\lambda M}$, with
$\pi_\kappa(1)$ as denominator for each seed. Exterior sites use
their prescribed frames. In a planar patch the $z$ mesh is $s\kappa$,
so $\pi_{s\kappa}(1)/\pi_\kappa(1)\to s^x$.
Thus this normalization gives precisely $s^{mx}$ times the density
in the $z$ frame by \cite[Theorem~A.1 and Lemma~A.4]{Surface}.
We take the mesh limit first, then remove any chart
approximation, all at fixed $T,\theta,Y,\lambda$. Write
$G=\lim_{\lambda\to\infty}G_\lambda$.

\begin{lemma}\label{handles:penalty}
The limits exist for $T\ge\log 4$. Through each finite order $L$,
$G$ has an expansion with error $O_{g,L,Y}(e^{-(L+\eta)T})$ for
some $\eta>0$, uniformly in $\theta$. A single finite real combination
of ordinary disk rows with $n$ private blocks gives all its coefficients
through $L$ on all such $Y$.
\end{lemma}

\begin{proof}
We first explain how to use an exact planar patch in the lattice
approximations. Take the sphere row with sewing coordinate $1/w$.
In the shifted matrices of \cite[Proposition~4.1]{Surface} write
$T=\log 4+qh+a+b$, $\theta=u+v$, for $a,b\ge0$, $h>0$ and
integer $q\ge1$. The common development is
\[
 \xi=\tfrac12 e^{-a+iu}w=2e^{qh+b-iv}z .
\]
Fill the row and all intervening annuli by the same planar grid,
including the origin. Match the exterior in a collar as in
\cite[Lemma~2.1]{Surface}, prescribing also the exterior mark frames.
This puts the sampling cells and the $w$ mesh entirely under the
control of the row. At fixed depth we can likewise keep the planar
grid up to any fixed circle strictly inside the column disk by
matching outside that circle. A mark at infinity is treated in
its regular frame.

\paragraph{Finite penalty.}
Expand $M^N$ on $E$. Assign each of $N$ points to a pair $i$,
integrate it in $D_i$ and insert it in block $i$. Off the diagonals
each integrand in the limit is just an ordinary normalized
measurement with $m+N$ disk marks. Denote the sum of the integrals
by $H_N$. We claim
\begin{equation}\label{handles:series}
 G_\lambda=\sum_{N\ge0}\frac{(-\lambda)^N}{N!}H_N
\end{equation}
with termwise extraction at every finite order.

For all $m+N$ points let $d_i$ now denote the nearest other point
distance capped at a fixed small number, less than one third of
the seed separation and less than the clearance to the rim.
Choose $x<\beta<1/5$. Each block spans a fixed distance, so each
point requires an arm in a disjoint box of radius proportional to
$d_i$. The normalized cost is at most $C_g d_i^{-\beta}$.
Indeed, iterate the dyadic arm ratio from \cite[Lemma~A.4]{Surface}
above a fixed lattice scale, using monotonicity between scales.
At $d_i=O(\kappa)$ omit the arm and use the same bound for
$1/\pi_\kappa(1)$. This covers repeated nearest sites. The exterior
boxes cost a fixed factor. The same product majorizes the continuum
endpoint costs in \cite[Proposition~4.1]{Surface}, so it also bounds
fixed-order errors after removal of their exponential factor and
coefficients by finite interpolation of the truncation.

For the $N$ moving points the integral of the square of the product
of $d_i^{-\beta}$ is at most $C_g^{N+1}(N+m+1)^N$. In fact, bound
each inverse power by a constant plus the sum over possible nearest
neighbors. In each term draw an arrow from every moving point to
its chosen neighbor or a constant. Integrate vertices without
incoming arrows first, at bounded cost. On a remaining cycle
integrate one vertex with its two incident factors by
Cauchy--Schwarz, using $4\beta<2$, and then remove the chain.
For the $m$ fixed seeds expand their squared factors using only
neighbors inside the respective caps. The caps are disjoint, so
one moving point contributes to at most one such singularity.
This integral is at most $C_g^{N+1}(N+1)^m$. Cauchy--Schwarz and
summation over assignments thus give a bound
\[
 C_{g,Y}^{N+1}(N+m+1)^{N/2}(N+1)^{m/2}
\]
up to a cutoff-dependent constant for the expansion. This is
summable against $|\lambda|^N/N!$ at each finite $\lambda$.
Intrinsic convergence for every separated list and dominated
convergence prove \eqref{handles:series}, including the asserted
extraction and continuity in the offsets. At fixed mesh the
exponential series could be integrated directly since $M$ was
bounded there.

\paragraph{Uniformity as the penalty increases.}
At each site sample independent Poisson variables of types $i$
with means $\lambda$ times the area of its cell in $D_i$ divided
by $\pi_\kappa(1)$. Reject if $C_i$ contains a site with a type-$i$
hit. Conditional on the configuration this implements exactly the
desired weight. All hits occur on the initial side of the transfer.

Use the middle bands and connectivity record of
\cite[proof of Proposition~4.1]{Surface}, following the planar
conditioning in \cite[Lemma~5.4 and Theorem~5.5]{Gand}. Retain the
identity of each private demand on every class carrying it.
In addition keep $n$ hit bits on \emph{every} live physical
class, including one with no seed yet. Take unions on merging,
rejecting a hit of the forbidden type as soon as it is detected.
Disconnected pieces of the same demand are tested separately
until joined. A disappearing class cannot meet any future seed
cluster, and a band component missing the inner frontier carries
no old bits. The ordinary rules for loss and merger of demands
are unchanged.

With $K$ transmitting components this enlarges the record count
by at most $2^{nK}(n+1)^K$, absorbed by the Gaussian tail in
\cite[\S4.1]{Surface}. Each transition density relative to the
next band law times counting measure is still at most one.
Dropping all hit tests bounds the initial density by the cost
of the $m$ disjoint seed arms. Only the exterior mark arms enter
the final bound. Thus the shifted determinant estimate of that
proof holds jointly for every finite $\lambda$ and the ordinary
rows, with constants independent of $\lambda$. Applying the
abstract argument of \cite[\S3.5]{Sphere} as in
\cite[Proposition~4.1]{Surface} gives a common finite list and
the stated strict error uniformly in $\lambda$. Uniqueness
identifies the coefficients with those in \eqref{handles:series}.

For each $Y$, evaluate at a fixed finite list of large depths and
angles on which the basis of the truncation has invertible evaluation
matrix. Since $0\le G_\lambda\le G_0$, the strict error gives
bounded coefficient vectors. Every subsequential limit expands
the same decreasing limit $G$ with that error, hence all agree.
We need no identification of $G$ with a lattice event of zero mass.

Finally regard the coefficients through $L$ on \emph{all} $Y$
as a single vector, inserting zeros for missing terms. The span
for ordinary rows with $n$ private blocks is finite dimensional by
the translated rank bound of \cite[Proposition~4.1]{Surface} and
finite interpolation. It is closed under componentwise integrals
and pointwise limits, since a finite invertible minor determines
all remaining coordinates by linear combinations. Apply this first
to \eqref{handles:series} and then to the limit in $\lambda$.
Conjugating the weights conjugates and exchanges the coordinates
$(\rho,\ell,d)$ and $(\overline\rho,-\ell,d)$. Reality of $G$
therefore allows us to take real parts of the weights.
\end{proof}

\subsection{Mass attached to an open crossing}

A contact with a segment forces a path across a band of fixed
width in row coordinates. To see why the penalty detects the
contact we need mass attached to the path, since its own sites
could carry very little mass.

\begin{lemma}\label{handles:mass}
Let $K\Subset U$ in a planar patch, and fix $c>0$. For independent
critical triangular sites with mesh $\kappa$ give each site mass
equal to its cell area divided by $\pi_\kappa(1)$. Then
\[
 \lim_{\tau\downarrow0}\limsup_{\kappa\downarrow0}
 \mathbb P\left(\begin{array}{c}
   \exists\text{ simple open path in }K\text{ of diameter }\ge c\\
   \text{whose component in }U\text{ has mass }<\tau
 \end{array}\right)=0 .
\]
The exception depends only on sites in $U$.
\end{lemma}

\begin{proof}
We adapt the lowest crossing argument of
\cite[Lemma~9.2]{Sphere}, giving the triangular-site estimates
here. Take a finite grid of lines in two lattice directions fine
enough that each such path spans a fixed normal distance on both
sides of one line. Move to the closest lattice lines with slack.
Cover the relevant lengths by $O(h^{-1})$ intervals of length $h$.
After the last hit of the line before reaching the positive
distance the path gives a crossing from one such interval to
the union of the three remote sides of a half-rhombus based on that line.
Its radius $r$ is fixed well below the normal span and the
clearance to $\partial U$, with $h\ll r$.

Use the interval and the three remote sides as opposite terminal
arcs of a quad and pick one intervening arc as the lower side.
If there is a crossing, select the lowest one. If it and our path
are in distinct components in $U$, two disjoint open paths run
from distance $O(h)$ to order $r$ about the interval midpoint.
Trim them from last inner exit to first outer hit in that annulus.
In each of the two intervening sectors an open join is impossible,
so triangular-site duality gives a closed separator between rims.
Trimming the rims with slack gives four alternating arms. At fixed
$r$ the mesh limsup of this probability is $o(h)$ by
\cite[Assumption~1.1, (1.3) and Appendix~B]{SS}. We may therefore
work with the finite list of lowest crossings and pay a total
error tending to zero with $h$.

\paragraph{An unexamined disk.}
For one quad add two artificial vertices outside it with
noncrossing fans to the two terminal arcs to order the paths.
Actual terminal sites retain their colors. Use the full lowest
simple path between the fan vertices, keeping its entire physical
portion even at repeated contacts with a terminal arc. Its selection
is determined by the path and the lower side. Indeed a competing
path going strictly lower gives a lower detour between two contacts,
possibly at a fan vertex. Splicing in such a detour gives a lower
path on that side. Equivalently take the lower envelope of the
competing crossings. Conditional on this selection the sites
strictly on the upper side are independent with their original law.

Except at arbitrarily small unconditional cost, the crossing stays
a fixed distance from a chosen point in the interior of the upper
boundary arc, by the annular one-arm bound. It also visits the
interior at a fixed positive clearance from the boundary. Indeed
a path confined to a very thin boundary strip would traverse one
of finitely many fixed side stretches, each blocked with high
probability by many disjoint transverse closed crossing tests.
Here and below we use Russo--Seymour--Welsh bounds and Harris
association for triangular sites \cite[\S2.1]{GPSpiv}.
The two exceptions are conditions on the selected path alone.
Join a point just inside the free boundary neighborhood to the
interior point of the path by a segment. Convexity gives fixed
boundary clearance. Stop where the distance to the path first
falls to a sufficiently small fixed $B$. We have a disk of radius
$B$ on the free side tangent to the path at a point $p$.

\paragraph{Trials in disjoint shells.}
Choose finitely many scales $s'\ll B$ with ratios exceeding $100$
and use shells $[s'/10,8s']$ about $p$. A ball of radius $s'/5$
at distance $s'$ along the inward normal lies inside the tangent
disk. In a small concentric ball count sites with open arms
extending past a surrounding circuit annulus, staying inside
the first ball. If $Z$ is this count and $b=s'/\kappa$, then
\[
 \mathbb E Z\ge c_1 b^2\pi_{1/b}(1),\qquad
 \mathbb E Z^2\le C b^4\pi_{1/b}(1)^2 .
\]
The first estimate follows from the arm probability to a fixed
fraction of $s'$. For two sites at lattice distance $l$ the
necessary disjoint short arms cost at most
$C\pi_{1/b}(1)^2(b/(l\vee1))^{2\beta}$ by the dyadic estimate
above. This also bounds the diagonal. Summing proves the second
estimate.

In a fresh sample of the full shell require $Z$ to exceed a fixed
positive fraction of its lower bound, an open circuit in the
small annulus, another around $p$ between $2s'$ and $5s'$, and
an open connector traversing both. A chain of boundedly many
overlapping rectangles gives the connector. Paley--Zygmund, RSW
and Harris give joint probability at least $c_2>0$, uniformly
for fine mesh. The larger circuit meets the geometric path, which
runs from $p$ beyond the shell. Follow the connection from the
small circuit and stop on first contact with that path. Before
contact it uses only free-side sites. The contact site is already
open. Thus, even if we fill the revealed portion afresh solely
for this trial, success gives the claimed attachment in the
actual configuration. The count and the small circuit stay
entirely on the free side.

Conditionally on the selected crossing the disjoint trials all
fail with probability at most $(1-c_2)^k$ for $k$ shells. By
\cite[Lemma~A.4]{Surface} the gain in normalized area on success
has mesh liminf at least a positive constant times $(s')^{2-x}$.
At fixed $h$, make the geometric exceptions small, then choose
$k$ and take $\tau$ below the smallest gain for those finitely
many scales. Use a union bound over the finite list of quads,
treating each crossing separately. Finally let $h$ decrease.
All tests take place inside $U$.
\end{proof}

\subsection{Intersection parity and the upper bound}

Consider a configuration on which some cluster $C_i$ reaches
$I_l$ for $l\ne i$, allowing a mesh-sized error in the $w$ plane.
A simple path in this cluster has a subpath of fixed positive
diameter in the band at distances $[\ve,2\ve]$ from $I_l$.
We may use a slightly smaller band for rounding. Choose an
enlargement $U$ of the band compactly in $D_i$, disjoint from
small boxes at every seed. Off the exceptional event of
Lemma~\ref{handles:mass}, $M\ge\tau$ for sufficiently fine mesh.
On the exception, necessary short arms in the seed and exterior
boxes are independent of it and pay for all normalization factors.
Consequently the normalized contribution of all such encounters
is bounded in the mesh and chart limits by a constant times the
sum of the exceptional probabilities and $e^{-\lambda\tau}$.
Take $\lambda\to\infty$ and then $\tau\downarrow0$. This discards
the encounters in estimating $G$.

In the remaining configurations choose any simple open path
between the partners of each pair and close it with its diameter,
correcting the endpoints to the nearest sites. Physical paths
of different pairs are disjoint by exactness. Each avoids every
foreign diameter. Thus the completed cycles intersect pairwise
once modulo two. The common center presents no difficulty since
each intersection is computed for two cycles at a time.
Their intersection matrix over $\mathbb F_2$ is $I+J$ with $J$
the all-ones matrix of size $n$. Since $n$ is even, $J^2=0$ and
this matrix has rank $2g$. The first homology of a genus-$h$
surface has dimension $2h$, so
\begin{equation}\label{handles:zero}
 G(T,\theta,Y)=0\qquad\text{if the genus of }Y\text{ is less than }g .
\end{equation}

Moreover no partners can be connected inside the embedded disk.
Choosing such a path would give a null-homologous cycle pairing
oddly with another cycle. Thus every seed reaches outside a fixed
smaller disk, and the $m$ seeds belong to distinct components
within it. Between radii $2s$ and a fixed smaller outer radius
there must be $m$ distinct open crossing components. Take simple
crosscuts there. In each sector between consecutive crosscuts,
duality supplies a closed crossing, since an open join would
connect distinct components in the disk. With fixed room for
trimming both rims this gives $j=2m$ alternating arms.

\paragraph{The cost of the arms.}
For clarity, take the mesh to zero at fixed radius ratio $R$.
For even $j$ the liminf and limsup of the alternating-arm
probability between circles are comparable to a common positive
$b(R)=R^{-\alpha+o(1)}$ as $R\to\infty$, with constants depending
only on $j$. Use the limiting exploration probability of Smirnov
and Werner \cite[\S4, (9), Remark~6 and (16)]{SW}. This uses
their fixed-ratio limit before the large-$R$ asymptotic.
For box annuli use Nolin's separation, extension and
quasi-multiplicativity estimates
\cite[Theorem~10 and Propositions~11 and 16]{Nolin}.
Bounded changes of either radius cost bounded factors, by
quasi-multiplicativity and disjoint RSW corridors at bounded
ratios. Inscribing and circumscribing boxes thus gives the same
comparison for boxes. In restricting arms to a shorter annulus
take last inner exits before first outer hits to keep their order.

Apply box quasi-multiplicativity at radii in ratio $1:R:RR'$
and take the mesh limit with both ratios fixed. For large $R,R'$
this gives
\[
 C_j^{-1} b(R)b(R')\le b(RR')\le C_j b(R)b(R').
\]
Iterate up to $R^k$, take $k$th roots and let $k\to\infty$.
It follows that $b(R)\asymp R^{-\alpha}$. The same bounds apply
with separated prescribed windows and short fences on both rims.

For every fixed $Y$ we may use the exact inner planar patch up
to a fixed circle in its chart, as in Lemma~\ref{handles:penalty}.
The annular tests are independent of the short seed and exterior
arms, which cancel the point normalizations up to constants.
We obtain, uniformly in $\theta$ for large $T$,
\begin{equation}\label{handles:upper}
 0\le G(T,\theta,Y)\le C_Y e^{-\alpha T}.
\end{equation}

\subsection{Routing opposite pairs through the handles}

We construct one unmarked $Y_g$ of genus $g$ and a fixed interval
of angles about zero on which, for all large $T$,
\begin{equation}\label{handles:lower}
 G(T,\theta,Y_g)\ge c_g e^{-\alpha T}.
\end{equation}
Use a fixed lift with a regular flat chart as in
\cite[Proposition~A.7]{Surface}, rescaling once to include the
closed unit disk with room. For $g=1$ we can take a flat torus,
for instance with periods $8$ and $8e^{i\pi/3}$.

Outside a smaller concentric circle we need $n$ disjoint tubes
joining opposite members of a cyclic list of $m$ mouths. Identify
opposite sides of a regular $4g$-gon in reverse boundary order.
All vertices coalesce, giving Euler characteristic $2-2g$.
Segments from a central circle to the side midpoints join up
to give the desired disjoint arcs. Carry the disk to the prescribed
one by an orientation-preserving homeomorphism, adjust the mouths
in a collar, smooth the arcs off the finite exceptional set and
thicken them. Finitely many regular mesh charts suffice for this
fixed part of the construction.

\paragraph{Landings and their continuations.}
Inside the planar chart take a box annulus from a fixed multiple
of $s$ enclosing all strips and seeds to a fixed small outer scale.
Leave collars on both sides to interpolate to round circles.
Require $j$ alternating arms with separated, fenced landings
on both rims, away from corners. The mesh liminf of this probability
is at least $c_g s^\alpha$. Read both rims in the same planar
sense. Disjoint crosscuts match the open lists by a cyclic shift.
Every cyclic shift commutes with adding $m/2$ to the index, so
every possible winding leads to the same opposite pairing.

On the inside, assign open landings to seeds in cyclic order.
In row units fix two radii just below and above $1/3$. In each
of $m$ disjoint angular sectors run an open route outward from
the seed and a U-shaped closed route around it. The bottom of
the U lies at the smaller radius, and the sides run out to
the two neighboring closed landings. Near the seed choose the
radial and angular slack first, then $\ve$ small enough that
the whole space inside this U up to the larger radius misses
the foreign strips. Beyond that radius the strips have ended.
Bend the routes there to meet the prescribed windows. The same
construction allows a fixed small interval of twists about zero
by interpolation. At each seed require a short arm, an enclosing
open circuit crossed by that arm and the end of the open route
crossing that circuit. On the outside, join opposite open landings
through their tube by an open corridor flanked by two closed
rails joining the corresponding neighboring closed landings.
At a closed landing shared by two routes, transverse and
overlapping longitudinal crossings in its buffer join both
branches to the same extended arm.

\paragraph{Paying for the joins.}
Here are details of the local extension from
\cite[Definitions~6--8, Theorem~10, Proposition~11 and
Lemma~12]{Nolin}. Use windows of length $\eta$ in units of
their rim scale, separated by much more than $\sqrt\eta$.
At an endpoint the fence is a transverse crossing in a rectangle
of outward length $\sqrt\eta$ and half-height $\eta$, linked
to the arm in the $\sqrt\eta$ neighborhood. The transverse spans
for the possible endpoints have a common interior interval.
Condition on the entire basic annulus, including its rim.
Put that rim at lattice coordinate $X=0$ with fresh sites at
$X\ge1$. Require a longitudinal crossing starting at $X=1$
in a strip inside the common span and running past the far
edge of the fence rectangle. For the intersection argument
append one edge back to $X=0$. The extended crossing must meet
the transverse one. Even if they meet only at the appended
vertex, that vertex is on the fence in the correct color and
adjacent to the fresh crossing. This test prescribes no rim
variable. Reverse coordinates on the other rim.

The short extensions and their links use prescribed buffers
disjoint for opposite colors outside the basic annulus.
Conditionally on that annulus, existence of the fenced family
is increasing in the open sites of the open buffers and in
the closed sites of the closed buffers. The union over admissible
basic paths preserves this property. Continue each longitudinal
crossing by a transverse join and a chain of overlapping
rectangles in the corridors above. All added tests use fresh
sites of their respective colors, so Harris association in
these signed variables gives a lower bound by the fenced
probability times the cost of the added tests, after averaging
over the basic annulus. For fixed $g$ these require a bounded
number of rectangles of bounded aspect ratio, including at
branches. By RSW and association their cost is bounded below
by a constant times the product of the short seed arm
probabilities.

\paragraph{Isolation on the whole surface.}
Run the extensions to two new rims beyond the short buffers
but before caps or branching, in disjoint corridors. Keep
extra length in each corridor past its new rim. Trim each
path at its last inner contact before its first outer hit,
taking simple crosscuts. Only the assigned corridors reach
the new rims. Opposite colors cannot meet, and if two same-color
crosscuts met, they would give a simple arc between their inner
terminals with interior off the rims. It cuts off a disk
adjacent to one of the intervening inner arcs. Both arcs contain
an opposite-color terminal, so one such terminal could not
reach the outer rim. This proves disjointness even with detours
in the short links.

Fix one pair. Its four flanking closed crosscuts are distinct
since $m\ge4$. The two regions between its respective flanks
are disjoint rectangles in the annulus. Join them at the outer
ends by the one tube and cap them separately at the inner ends.
The resulting disk contains the pair and misses all other seeds
and the forbidden strips for this pair. Its boundary follows the
four crosscuts and uses side curves through the assigned cap,
rail and landing corridors.

Let $p$ be either seed site of pair $i$ and $q$ any other
pair's seed site or any site sampled in $D_i$,
with the cell rounding covered by the clearance. The actual
closed-site walk agrees with this disk boundary on the four
crosscuts. Its other portions can be replaced by the side
curves in the complement of $p,q$, since each individual corridor
is contractible there. The extra lengths keep returns past the
trimming points in the same corridors. Thus the walk and the
boundary are homologous modulo two in the twice punctured
surface, even if different pairs share closed branches. Every
path from $p$ to $q$ has odd intersection with the boundary,
hence must hit the closed walk. An open path cannot do so.
Together with the constructed open joins this proves exactness
and $M=0$ already on the mesh. Dividing out the seed arms by
\cite[Lemma~A.4]{Surface} proves \eqref{handles:lower} at
every finite penalty and then in the limit.

\subsection{The scalar coefficient and the eigenvector}

\begin{proof}[Proof of Theorem~\ref{thm:genus}]
For every $Y$, \eqref{handles:upper} excludes all terms of
real order below $\alpha$ and all positive log degrees at
real order $\alpha$. Indeed project onto one angular frequency,
take the least real order with a nonzero term and the highest
degree there, and divide by the corresponding real exponential
and power of $T$. A forbidden term would give a nonzero
trigonometric polynomial in $T$ tending to zero, impossible
by its mean square.

Average over $\theta$ on $Y_g$. By nonnegativity and
\eqref{handles:lower} this average times $e^{\alpha T}$ is bounded
below by a positive constant. By Lemma~\ref{handles:penalty}
it equals a finite trigonometric polynomial plus $o(1)$.
Its mean in $T$ therefore gives
\[
 c_{\alpha,0,0}(G,Y_g)>0 .
\]
In particular complex exponents of the same real order cannot
account for this lower bound. For each finite $L\ge\alpha$
apply Lemma~\ref{handles:penalty} to reproduce all coefficients
through $L$ by a finite real combination. By \eqref{handles:zero}
it kills every such coefficient on every lower genus.
The column of $Y_g$ in the scalar coefficient matrix at $\alpha$
thus lies outside the span of the lower-genus columns.
Since the matrix has finite rank this gives a strict rank increase.

Take the combination for $L=\alpha$ as a vector $w_*$ in the
realization of Theorem~\ref{flow:realization}, with row offsets
$(\log 2,0)$. Write $f_0(Y)$ for the column functional of
the exterior $Y$ at offsets $(\log 2,0)$ as well.
An additional radial time $t$ gives $T=t+\log 4$. Let $v_g$
be the projection of $w_*$ onto the joint block $(\alpha,0)$
and write $S(t)=e^{-\alpha t}e^{-tN}$ there. For each of these
columns the constant and linear coefficients of $e^{-\alpha t}$
at spin zero are
\[
 f_0(Y)v_g=4^{-\alpha}c_{\alpha,0,0}(G,Y),\qquad
 -f_0(Y)Nv_g=0 ,
\]
since all the positive log degrees vanish. Columns with other
shared counts give zero by the sector rule. These original columns
separate the block. Indeed, composing every shifted column with
one common $S(H)$, $H\ge\log 2$, brings it into the original
family by shrinking its coordinate disk and changing the angle.
For offsets $(b,v)$ replace the column coordinate $z$ by
$e^{b+H-\log 2-iv}z$.
The shifted columns separate, and $S(H)$ is invertible on the
block. It follows that $Nv_g=0$. The positive pairing on $Y_g$
makes $v_g$ nonzero. Since the change of disk preserves genus,
the same argument extends vanishing to all shifted lower-genus
columns, now using $S(H)v_g=e^{-\alpha H}v_g$. Thus they
annihilate the rotation-invariant vector at every depth.

Finally let $A$ be the closed span of the ordinary disk rows
with $n$ private blocks at the original offset. Shifts and
rotations preserve $A$. Against every column an extra shift
$(t,\phi)$ sends the marks to $e^{-t+i\phi}w_i$ and multiplies the
result by $e^{-m'xt}$ for a row with $m'$ marks. Separation gives
the same identity in the Hilbert space.
Choose $h>0$ so no other exponent at real order $\alpha$ gives
$e^{-\alpha h}$ at time $h$, possible by local finiteness.
The Riesz projection of $S(h)$ there preserves $A$, as in the
planar projection argument of \cite[proof of Corollary~14.3]{Gand}.
Indeed the resolvent preserves $A$ near infinity by the Neumann
series and then throughout its connected domain by analytic
continuation against the annihilator of $A$. Here $S(h)$ is
compact, so the spectrum is countable with only possible
accumulation at zero. Integrate the resolvent around the isolated
eigenvalue. The spin-zero circle average also preserves $A$,
and the product of the two projections gives the joint projection.
Hence $v_g\in A$.
\end{proof}

The finite combination can depend on the cutoff. The all-depth
conclusion concerns a vector in the closed span. The argument
gives a separating order for each genus without determining
the least such order.
\section{Observing an annulus in the plane}\label{sec:observer}

An exterior with handles can join open clusters in ways that a planar
exterior cannot. We keep a planar exterior and change the function of the
clusters that we integrate. The change costs a factor depending on the
number of clusters crossing a fixed annulus. We will need control even
when their contacts on the outer rim are arbitrarily close.

Work in the chart of Theorem~\ref{thm:scalar}. Take two concentric round
annuli $B,B'$ with positive gaps, in this order outwards, separating
the moving marks $I$ from the fixed marks $J$. Both annuli lie inside
the chart. Write $m=|I|\ge1$, $n=|J|$. Use either the contracting
configuration with incoming factor $L=\exp(-mxT)$ or a small displacement
of one mark in a fixed frame, with $L=1$ and every other mark in $J$.
Keep a fixed margin to the annuli. In the contracting case we may
restrict to late depths. Write $a_\delta=\pi_\delta(1)$ for the
whole-plane probability of an open arm from a site to radius one at
mesh $\delta$. Take disjoint exterior mark disks of radii $l_j$ clear of
the common collar and set $D_J=C_0^n\prod_{j\in J}l_j^{-x}$ as in
\cite[Proposition~4.1]{Surface}.

An \emph{anchor} is a deterministic round disk compactly inside $B$.
Wire together the open sites in it as one label. For each anchor we
require two open circuits around its center joined by an open path,
one circuit strictly inside the disk and the other strictly outside.
A fixed finite list of crossings of rectangles in $B$ certifies these
conditions with slack. Use a list $\mathcal D$ of $p$ anchors with
disjoint closures. Each disk and its witness template fit with room inside an axis-parallel square compactly contained in $B$. These squares may overlap. Let $A$ be an atom of finitely many quad crossings
compactly in $B$, requiring all these certificates. We use generic
polygonal quads, so their bits converge jointly with the quad field.
For a partition $\sigma$ of the inner marks and the anchors, require
that no inner mark be isolated. An anchor may be alone. The plane
quantity to be estimated is
\begin{equation}\label{observer:atom}
 G_{\mathcal D,\sigma,A}
   = L\lim_{\delta\downarrow0}a_\delta^{-m}
        \mathbb P_{\rm pl}(A,\ \text{global wired partition}=\sigma).
\end{equation}
Here the moving marks are sites. We use generic anchor radii within
the slack in their certificates, chosen once for a countable set of
real arrangements.

\begin{proposition}[Reduction to planar observations]\label{observer:reduction}
The limits in \eqref{observer:atom} exist for such choices. Suppose
their values on a countable dense real set extend holomorphically to
a common connected neighborhood of the real parameters being considered,
with bound
\begin{equation}\label{observer:cost}
 |G_{\mathcal D,\sigma,A}(\zeta)|
       \le M(\zeta)\exp(o(p^2))\,\mathbb P_{\rm pl}(A).
\end{equation}
Here $M$ is locally bounded, and the numerical factor depends only on
$p$ for fixed geometry of the annuli and moving configuration. Then
the surface scalar for any fixed test $\Phi$ of the exact partition vanishing
on partitions with a singleton extends there with bound
$C D_J\|\Phi\|_\infty M(\zeta)$. The constants are uniform on separated
patches with the stated margins. The same assertion holds for
interpolation of limits on a finite real list against a common unit
dual test of an outgoing record, with $\|\Phi\|_\infty$ replaced by
one, as specified below.
\end{proposition}

The factor $\mathbb P_{\rm pl}(A)$ allows us to take arbitrarily fine
measurements in $B$. In Section~\ref{sec:cut} we will use
\[
 M(T,\theta)=C\exp\!\big(C X+C\log^2(2+|Y|)\big),\qquad T=X+\ii Y,
\]
on $X>A_0+2\log(2+|Y|)$ and a fixed small complex strip in $\theta$,
and a constant bound for small displacements of a single mark.
We prove the proposition in stages, starting with an identity valid
for every configuration of the band.

\subsection{Changing the exterior}

Use the common lattice preparation of \cite[Lemma~2.1 and
Theorem~A.1]{Surface}, first taking the mesh limit and then removing
the chart error. We can use the same triangular grid through $B'$ for
the plane and surface completions and for a finite list of positions.
Let $W$ denote the sites and their states in $B$. As in
\cite[\S5.1]{Surface}, number its open components meeting both
frontiers by a set $D$ of $p$ ports. A frontier consists of the
sites adjacent to the next region. The inner region with $W$ gives a
partition $P$ of $I\cup D$ and the outer region with $W$ gives $Q$
on $J\cup D$. Include the edges incident from the respective regions.
A closed mark is treated as isolated. The two partitions are independent
given $W$. Components of $W$ meeting only one frontier have already been
accounted for on that side. Every passage through $W$ uses a port, so
the final partition is $(P\vee Q)|_{I\cup J}$, where $\vee$ takes the
transitive closure of both relations. We extend partitions by singletons
when increasing the label set. Let $Q_0$ be the analogous outer partition
on $D$ in the plane, with no exterior marks.

Require an arm from each exterior mark to one third its disk radius,
an event $E$ necessary for a nonzero test. For every formal $P$ we
construct a table $h_W$ satisfying
\begin{equation}\label{observer:identity}
 a_\delta^{-n}\mathbb E_{\rm surf}
  [\id_E\Phi((P\vee Q)|_{I\cup J})\mid W]
    = \mathbb E_{\rm pl}[h_W(P\vee Q_0)\mid W].
\end{equation}
It will be independent of all inner positions. The transform below is the usual incidence factorization for a function of a join \cite[Theorem 3.1 and Remark 3.1]{Join}. For planar closure with parity see \cite[Proposition 4.3 and Section 5.1]{Gand}. We will need a bound for a ratio of probabilities, with both probabilities conditioned on the same observed band.

Order partitions by
refinement, from fine to coarse. On the full $k=m+n+p$ labels write
$f(\lambda)=\Phi(\lambda|_{I\cup J})$ and use
\[
 f(\lambda)=\sum_{\eta\ge\lambda}b_\eta,\qquad
 b_\eta=\sum_{\tau\ge\eta}\mu(\eta,\tau)f(\tau).
\]
The M\"obius coefficient is the product over blocks of $\tau$ of
$(-1)^{s-1}(s-1)!$ for $s$ constituent $\eta$-blocks. Indeed, summing
over intermediate partitions amounts to summing the signs of
permutations by cycle decomposition in each block. This vanishes unless
each $s=1$, and $|\mu|\le k!$.

For $H$ a partition of $I\cup D$ put
\begin{equation}\label{observer:ratio}
 \begin{aligned}
 u_\eta&=a_\delta^{-n}\mathbb P_{\rm surf}(E,Q\le\eta\mid W),&
 v_\eta&=\mathbb P_{\rm pl}(Q_0\le\eta\mid W),\\
 h_W(H)&=\sum_{\eta\ge H} b_\eta\, u_\eta/v_\eta .
 \end{aligned}
\end{equation}
Closing a layer just outside $B$ leaves the ports distinct, so all
$v_\eta>0$. Since $P\vee Q\le\eta$ means $P\le\eta$ and $Q\le\eta$,
\eqref{observer:identity} follows term by term. If a particular
$i\in I$ is isolated in $P$, the left hand side vanishes. Joining with
$Q_0$ preserves this isolation. The averaging operator on that set of
partitions is triangular with positive diagonal by the same closed
layer event. Thus $h_W$ vanishes whenever an inner mark is isolated.

To bound the ratio, sample the common exterior up to and including
$B'$. Let $U_\eta$ be the event that the joins of ports so far all
refine $\eta$. It is necessary for $Q\le\eta$ and independent of the
exterior arm boxes. A closed circuit in $B'$ prevents further joins.
Both the circuit event and $U_\eta$ are decreasing in the fresh sites.
Harris's inequality, the Russo--Seymour--Welsh estimates (RSW) and
the arm ratios of \cite[Lemma~A.4]{Surface} give
\[
 u_\eta\le D_J\,\mathbb P(U_\eta\mid W),\qquad
 v_\eta\ge c_{B'}\,\mathbb P(U_\eta\mid W).
\]
The common probability cancels however small it is. Consequently, for
sufficiently fine mesh,
\begin{equation}\label{observer:table}
 \|h_W\|_\infty\le c_{B'}^{-1}D_J\|\Phi\|_\infty q_p,\qquad
 q_p=\Bell(k)^2 k! .
\end{equation}
The crossing estimate \cite[(4.1)]{Surface}, following Aizenman
\cite[\S3]{Aiz}, and $\log q_p=O_{m,n}((p+1)\log(p+2))$ imply for
every fixed $1\le s<\infty$
\begin{equation}\label{observer:tail}
 \sup_{\delta\text{ small}}\mathbb E[q_p^s\id_{\{p>K\}}]
      \le C_s\exp(-c_s K^2).
\end{equation}
A nonzero table value also requires an arm from each inner site in a
separate box inside the hole of $B$. These boxes are independent of
$W$. In the contracting case choose their sizes fixed in the $w$
coordinates and multiply their probabilities by $L a_\delta^{-m}$.
The center ratios give a uniform bound in mesh limsup at each real
arrangement, since the factors $\exp(xT)$ cancel $L$. The displacement
case uses fixed boxes. Thus the tail estimate also controls the error
in real scalar values, uniformly after taking the indicated limits.

\paragraph{Outgoing records.}
For the norm in Theorem~\ref{thm:norm}, work in units of the reading
radius in Section~\ref{sec:flow} and take $B,B'$ strictly inside it.
For one reading band $W'$ let the final table have $L^2$ norm at most one
for band law times counting measure on records. Its maximum modulus
$G(W')$ over records has expectation at most one by Cauchy--Schwarz.
Use zero on rejection. For displacement of just one mark take the
others as fixed exterior marks with disjoint arm boxes clear of $W'$.
Their arms are necessary even for a single shared demand, which must
reach the outgoing band.

Given $W$, sample the exterior $\omega$ through $W'$ and call its
partition on $D$ by way of $W$ the relation $R$. The tested record is
$f_\omega(P\vee R)$ for a table on $I\cup D$ bounded by $G(W')$.
Indeed, retain the marks and outgoing terminals of each outer component
with its port contacts, keeping also the components without contacts.
The join supplies all remaining connections. A lost class must have
completed a private demand, and an illegal loss or merger cannot be
repaired. This gives the record test on coarsenings of $R$, extended
by zero elsewhere, vanishing on isolated moving labels. With the
corresponding expansion coefficients $b_{\eta,\omega}$, replace
$b_\eta u_\eta$ in \eqref{observer:ratio} by
\[
 a_\delta^{-n}\mathbb E[
    \id_E b_{\eta,\omega}\id_{\{R\le\eta\}}\mid W].
\]
Here $n$ counts only the remaining fixed marks. Conditional on $W$,
$U_\eta$, the arm boxes and $G(W')$ use disjoint sites. The same ratio
bound follows with $k=m+p$ and unit test cost, as does the triangular
isolation argument. In particular the bound is independent of the
reading width. For each width the test can vary with mesh, provided
it is common to the real list. No continuity of a microscopic record
test is needed.

\subsection{Landing the ports on disks}

\begin{lemma}\label{observer:landing}
For every tolerance there is a finite list of anchor arrangements with
certificates such that, except on a $W$-event of mesh limsup probability
below the tolerance, we may assign a separate anchor to each port.
Both certified circuits belong to its port in $B$. In the plane the
global partition on $I\cup D$ is unchanged when these anchors replace
the ports.
\end{lemma}

\begin{proof}
Every port has a simple open subpath of fixed minimum diameter in a
compact middle band, by last exit from the smaller radius. Use the
lowest crossings in the proof of Lemma~\ref{handles:mass} in
Section~\ref{sec:handles}, adapting the geometry of
\cite[\S9.1]{Sphere}. Recall why a finite list suffices. On the fixed
grid of lines the short base intervals of length $b$ number $O(1/b)$.
If a crossing from one interval and the lowest such crossing belong
to different components in $B$, they supply two open arms from
scale $O(b)$ to fixed distance. After trimming to that annulus,
each of the two sectors has a closed separator by planar duality.
The four alternating arms cost $o(b)$ in mesh limsup
\cite[Assumption~1.1, (1.3) and Appendix~B]{SS}. Thus on fixing $b$
small, all the ports meet the listed lowest crossings except at
arbitrarily small cost.

For each present crossing separately, condition on the entire physical
part of the lowest path between the two ordering vertices, retaining
all repeated contacts with the terminal arcs. The sites on the free
side are fresh. As in Lemma~\ref{handles:mass}, outside a further
exception of arbitrarily small probability there is a free tangent
ball of fixed positive radius with contact $q$ at fixed clearance from
the quad boundary. In disjoint shells of radii $[s/10,8s]$ about $q$,
for $s$ sufficiently small, use the free ball of radius $s/5$ at
inward normal distance $s$. Select a center within $s/1000$ of its
center from a deterministic finite net. Require two open square
circuits about this center at respective maximum-norm distances in
\[
 (s/100,s/50),\qquad (s/12,s/10),
\]
and an open connection between them. A round disk of radius near
$s/25$ lies strictly between them. Finitely many overlapping rectangles
with transverse crossings certify the two circuits and their connection,
with room to perturb sides and corners. Their sites all lie on the
free side.

In a fresh full shell require in addition an open circuit about $q$
between $2s$ and $5s$ and a corridor from inside the small circuits
through this large one. Harris and RSW give a uniform positive
probability. Use fresh sites on the exposed side solely for this
trial. The large circuit must hit the geometric crossing running from
$q$ beyond the shell. Follow the corridor and then, if needed, the
large circuit up to the first hit of the crossing. This retains only
free sites up to an already open contact. Thus each trial supplies the
required attachment with conditional probability bounded below.
Failure for finitely many disjoint shells decreases geometrically in
their number. After fixing $b$ use enough shells and sum errors over
the finite list of crossings, conditioning on just one crossing at a
time.

The outer circuits for distinct ports cannot meet or nest, since both
ports extend beyond the small boxes. Hence the disks have disjoint
closures. Choose the first successful assignment by a fixed rule on
$W$. Each disk meets its port by the inner circuit. Any path from its
wired sites to another terminal must cross the outer circuit, and we
can reroute along that circuit. Applying this replacement at every
disk rules out spurious joins through several wires. All arguments
hold for radii in fixed open intervals around the chosen ones.
\end{proof}

\subsection{Projecting onto the quad field}

Take a countable dense real list and prepare the common charts diagonally
on its successive finite subsets as in \cite[Lemma~2.1]{Surface}.
For record tests take any convergent subsequence of the values on the
given finite list. In either case the same observed band and the same
functions of $W$ apply throughout the list at each stage.

For each $p$ enumerate the union of the finite anchor lists from
Lemma~\ref{observer:landing} for tolerances decreasing to zero. At each
mesh use the first successful assignment for the actual count $p$,
and zero if none succeeds. Let $h_{\delta,\mathcal D}$ be $h_W$ with
the ordered disk labels in place of ports on this assignment and zero
otherwise. Each coordinate is bounded. Take a joint subsequential
weak limit of these countably many coordinates and the plane quad
field on an exhaustion, including its restrictions to $B$ and both
complementary open regions. We use the compact field spaces and
restriction theorem of Schramm and Smirnov
\cite[Theorem~1.13 and Corollary~5.2]{SS} and the unique triangular
field law of Garban, Pete and Schramm \cite[\S2.3]{GPSpiv}, as in
\cite[Appendix~A.1--A.2]{Surface}.

Denote the conditional mean of each limiting table given the field in
$B$ by $H_{\mathcal D}$. It is also the conditional mean given the full
field. Indeed, the limiting tables together with the band field are
independent of the two complementary restrictions, by testing compact
internal restrictions on disjoint sites and exhausting. The three
restrictions determine the full field by factorization across the two
smooth rims \cite[Theorem~1.19]{SS}. The $H_{\mathcal D}$ vanish at
isolated inner marks and are supported on their certificates by joint
convergence of the finitely many crossing bits. Since at most one
assignment contributed before projection, conditional Jensen and
\eqref{observer:tail} give
\begin{equation}\label{observer:summed}
 \left\|\sum_{|\mathcal D|>K}\max_\sigma
            |H_{\mathcal D}(\sigma)|\right\|_{L^s}
 \le C_s D_J\|\Phi\|_\infty \exp(-c_s K^2)
 \quad (1\le s<\infty,\ K\ge0).
\end{equation}
The full sum has the same bound without the exponential. These bounds
follow first for finite sums, then by monotone convergence. At bounded
$p$ a sufficiently long prefix makes the remaining cost arbitrarily
small, by the finite lists for each tolerance and \eqref{observer:table}.
For outgoing records use the unit test cost throughout.

\paragraph{The global partition.}
Temporarily replace each inner site by a wired disk of radius $t_i$
centered at the approximating site. For generic radii the resulting
partition $\Sigma_{\mathbf t,\mathcal D}$ is a function of the limiting
plane field, jointly approximable with the tables. Here are the
details. Test each pair of disks for an ordinary open path between
them, then take the transitive closure of the successful pairs to
implement wiring. Inside a sufficiently large square use the
two-terminal networks of Garban, Pete and Schramm
\cite[Definitions~3.2, 6.6--6.8 and Proposition~6.9]{GPSnc}
as in \cite[Appendix~A.1]{Surface}. An escape beyond the square costs
arbitrarily little by independent trials for a closed circuit about all
the disks. Increase and decrease the two radii by a common multiplier.
A connection between the smaller disks staying well inside the square
gives an edge between terminals of fine finite nets inside the
intermediate disks. Conversely such an edge gives a path between the
larger disks. The terminal sizes and boundary clearance can be chosen
smaller than the slack, allowing for mesh rounding.

These finite tests converge jointly with the field. Thus the upper
limiting connection probability at the smaller radii is at most the
lower limiting probability at the larger ones. The monotone envelopes
agree except at countably many multipliers. At continuity points the
finite tests approximate the indicator in probability, so it passes
against every bounded coordinate of the joint limit. Fubini along
radial scaling gives simultaneous generic choices for all pairs on the
countable list, first fixing anchor radii in their windows for almost
every choice of the inner radii. This also proves the joint assertion
for the partition.

\paragraph{Returning to sites.}
Write $A_\delta(t,1)$ for the probability of an arm from the disk of
radius $t$ to radius one and $p_1(t)$ for its positive limit at
continuity radii \cite[Lemma~A.4]{Surface}. The contribution of
$\mathcal D$ at a real arrangement is
\begin{equation}\label{observer:integral}
 L \lim_{\max_i t_i\downarrow0}
   \left(\prod_i p_1(t_i)^{-1}\right)
   \mathbb E_{\rm pl}
      [H_{\mathcal D}(\Sigma_{\mathbf t,\mathcal D})].
\end{equation}
To justify the limit, fix the arrangement and search from outside for
open circuits about the sites in the disjoint bands
$[t_i^{2/3},t_i^{1/3}]$ inside the hole of $B$
\cite[Lemma~A.2]{Surface}. On success, expose everything outside the
circuits. Every contributing mark must attach to its circuit, since
an isolated inner label has zero weight. Given these attachments the
partition is the one on the circuits and the anchors. By the calibration
of \cite[Lemma~A.3]{Surface} with $R=t_i^{3/4}$, the attachment
probabilities from site and disk, divided respectively by $a_\delta$
and $A_\delta(t_i,1)$, agree to relative error $O(t_i^c)$.
On failure bound the weight by its maximum. Failure is decreasing,
whereas the necessary short arms out of the separate neighborhoods
are increasing. Harris and the center ratios with fixed-ratio extension
therefore bound the normalized error in mesh limsup by a constant times
$\sum_i t_i^c$, decreasing $c>0$ if needed.

This comparison works for the original bounded microscopic coordinate,
and also for $\id_A\id_{\{\sigma\}}$ as a table. At each fixed generic
choice of radii the disk values converge by the network approximation.
The error tending to zero therefore gives existence and independence
of the shrinking limit along generic choices, and proves
\eqref{observer:atom} for the plane sequence itself. No rate of
shrinking uniform in depth is needed. Summing \eqref{observer:integral}
over assignments gives the original scalar on the real list. Indeed
the discarded tails are uniformly small there by the independent
inner arms, \eqref{observer:tail} and the finite-prefix estimate.
The tails are absolute, since one can multiply any finite group of
microscopic tables by separate constants of modulus at most one before
passing these bounds to the limit.

\begin{proof}[Conclusion of the proof of Proposition~\ref{observer:reduction}]
For each fixed assignment and partition approximate the bounded
$H_{\mathcal D}(\sigma)$ by conditional expectations on increasing
finite quad algebras in $B$ containing its certificate bits. One may
take a countable generating family with generic sides by choosing
continuity quads densely in the quad topology
\cite[Corollary~5.2]{SS}. At real parameters the cost of replacing
one coefficient is bounded by a constant times its $L^1$ error.
Indeed, a contributing disk of small radius $t$ must connect outside
a fixed neighborhood of radius $u$. Inside that neighborhood finite
network tests between nets near radii $2t$ and $u/2$ are necessary
and imply an arm between $3t$ and $u/3$, with slack. They have
probability $O_u(p_1(t))$ by \cite[Lemma~A.4]{Surface}, perturbing
to nearby continuity radii. Such tests in the separate neighborhoods
are independent of each other and of the band field. This proves the
claim through the shrinking limit.

By \eqref{observer:cost} the sum over atoms for one coefficient costs
at most
\[
 M(\zeta)\exp(o(p^2))\,\mathbb E|H_{\mathcal D}(\sigma)|.
\]
The $\Bell(m+p)$ possible partitions and the subquadratic exponential
are absorbed by \eqref{observer:summed}. Normal families, first for
the finite algebras and then for the increasing lists of assignments,
supply the stated interpolation. For the surface scalar continuity
on the real set and holomorphic uniqueness give the required extension.
For record tests the same compactness argument gives a function with
the prescribed finite list of values.
\end{proof}

\subsection{Converting a loop cutoff to marked sites}

We next give a finite comparison used to evaluate
\eqref{observer:atom} in a large disk with closed exterior.
Interpolate the signs $+1$ for open and $-1$ for closed linearly in
each triangle. The zero contours are disjoint simple polygons. Each
positive triangle portion is convex and contains a positive vertex,
and neighboring portions meeting across an edge share a positive
vertex. Hence the positive regions represent precisely the open
clusters. A label has one bit per loop, recording whether the loop
surrounds it. Equal columns mean membership in the same region, by
successively cutting along the loops. An odd column sum means open,
since the exterior is closed.

On $A$ delete loops wholly contained in any anchor disk. For the other
loops use the bit of the anchor center. To see this rule, take a point
on each inner open circuit as representative. It is joined to the outer
circuit, hence no deleted loop separates it from any other intended
representative. A loop separating the center from its inner circuit
would lie inside that circuit and be deleted. This also recovers the
open color of the anchors. The representatives alone need not capture
all the effects of wiring. One disk can lie inside another's outer
circuit on a general atom $A$.

Let $L_B$ be the partition generated by ordinary open paths between
anchor disks staying inside either of their two template squares. Take its join with the partition of the
representatives and the sites. This gives exactly the wired partition.
Indeed, cut a wired path into ordinary paths between successive labels.
A disk-to-disk path leaving both squares meets both attached outer circuits,
and a path from an anchor to a moving site meets that anchor's outer
circuit. Thus the representatives record these connections. The other
disk-to-disk links are in $L_B$, and every such link is available
after wiring. Erasing singleton bits at moving sites leaves every anchor bit unchanged.

Call a remaining loop a \emph{singleton at $i$} if it surrounds just
the inner mark $i$ among all labels, including the anchors. The
site event $S_\sigma$ requires the prescribed open partition.
For $Q_\sigma(\ve)$ require every singleton to have interior conformal
radius at most $\ve$ at its mark, then omit all singleton coordinates.
Require the partition by equality of the remaining columns, joined
with $L_B$, to equal $\sigma$, and require odd weight at each inner mark. Thus the regions
obtained by omitting these coordinates must be open.

\begin{lemma}[Singleton conversion]\label{observer:conversion}
There are numbers $b_{\delta,\ve}$ depending only on the mesh and
cutoff, bounded above and away from zero in the successive limits
$\delta\downarrow0$ and $\ve\downarrow0$, for which
\[
 \lim_{\ve\downarrow0}\limsup_{\delta\downarrow0}
 \left|
 \ve^{-mx}\mathbb P(A,Q_\sigma(\ve))
 -b_{\delta,\ve}^{\,m} a_\delta^{-m}\mathbb P(A,S_\sigma)
 \right|=0 .
\]
The comparison is uniform at fixed positive clearances between inner
marks and from them to $B$ and the boundary, for fixed $m$.
The same comparison without $A$ or anchors holds in a simple lattice
polygon conditional on arbitrary exposed rim colors and exterior joins.
In this case the test prescribes an exact open partition without
singletons on the inner and fixed exterior marks. Omit only interior
loop singletons, retain the separating crosscuts and read colors from
the rim. Each inner label must have an inner mate or reach the rim.
\end{lemma}

\begin{proof}
First fix a simple open circuit $C$ around a site $o$ and work with
the fresh sites inside it. Write $S_C$ for attachment to $C$ and $Q_C$
for the test that all surrounding contours inside $C$ have conformal
radius at most $\ve$ at $o$. If $o$ is in the positive region joined
to $C$, set its residual radius to zero. Otherwise the component of
the complement of the closure of that region containing $o$ is the
interior of the outermost surrounding contour. Its conformal radius
dominates all nested radii. Opening vertices increases the interpolated
function pointwise and enlarges the connected positive region. Domain
monotonicity therefore makes $Q_C$ increasing. On $Q_C$ the region
comes within $\ve$ of $o$ by the inradius bound, and coming within
$\ve/8$ suffices by Koebe's quarter theorem. For an open circuit $C'$
inside $C$ enclosing the ball of radius $3\ve$, it follows that
\[
 Q_C=Q_{C'}\cap\{C'\leftrightarrow C\}.
\]
Indeed, to come near $o$ the region must hit $C'$, and once joined,
its part inside $C'$ is precisely the region wired to $C'$. The
same factorization holds for $S_C$.

Take $\delta\ll\ve\ll R$, with $C$ outside radius $5R$.
Choose a deterministic lattice circuit $D_*$ between $R$ and $5R/4$
enclosing the ball of radius $R$. Force it open for the auxiliary
tests $Q_{D_*},S_{D_*}$ alone. Each target event for $C$ implies its
auxiliary event, and the actual sites of $D_*$ remain available to
the target. We adapt the calibration coupling of
\cite[Lemmas~A.2--A.3]{Surface} to these two tests.

Couple the laws conditioned respectively on $Q_{D_*}$ and $S_{D_*}$
with one common fresh uniform at each adaptive site reveal. Each
conditional probability of open is at least $1/2$ by Harris on the
remaining product, since both events are increasing. Uniforms at most
$1/2$ supply a lower independent sample in which to search from inside
for a surrounding open circuit $C'$ in $[4\ve,R/2]$. Revealing the
same next site in both copies preserves the conditional marginals.
Indeed for each copy the conditional expectation of any terminal
observable given its own revealed sites is a martingale in the joint
history, by the sampling rule at the next site. Failure of the search
costs $O((\ve/R)^c)$.

On success reveal through $C'$, leaving its exterior untouched.
The two remaining laws are product conditioned only on $C'$ reaching
the forced wire $D_*$. Draw them identically. Both targets now ask
that $C'$ reach $C$ using actual states. On failure either target
still needs an open path from the band $[3R/2,2R]$ to $C$ staying
outside radius $3R/2$, by last exit. Call this event $J_*$. Its
sites are untouched and independent of the conditioning. Thus the
conditional target probabilities differ by at most
$O((\ve/R)^c)\mathbb P(J_*)$.

Each is at least $c_0\mathbb P(J_*)$. Indeed impose, together with
$J_*$ and the auxiliary event, open circuits in $[R/2,3R/4]$ and
$[5R/2,3R]$ and a radial open path from $R/3$ to $4R$. These extra
events cost a constant by Harris and RSW, using the actual sites of
$D_*$ for the added crossings. The inner circuit inherits the wired
test inside it from the auxiliary event. It reaches $C$ via the
radial path, the outer circuit and $J_*$. This proves the relative
comparison. Use the same auxiliary wire for a reference circuit $C_*$
at radius $1+O(\delta)$, with $5R<1/2$. The auxiliary probabilities
cancel to give
\[
 \frac{\mathbb P(Q_C)}{\mathbb P(S_C)}
  =\frac{\mathbb P(Q_{C_*})}{\mathbb P(S_{C_*})}
       (1+O((\ve/R)^c)),\qquad
 b_{\delta,\ve}
   =\frac{a_\delta\,\mathbb P(Q_{C_*})}
          {\ve^x\,\mathbb P(S_{C_*})}.
\]
Use translates of the same reference at all sites.

The wired site probability at $C_*$ is comparable to $a_\delta$
by sandwiching between ordinary arm lengths with mesh slack.
The proximity tests bound $\mathbb P(Q_{C_*})$ from above by an
arm from radius $2\ve$ to $1/2$ and from below by one from
$\ve/8$ to $2$. For a fixed outer radius $l$ and small $s$,
\[
 \frac{\pi_\delta(l)}{\pi_\delta(s/2)}
   \le A_\delta(s,l)
   \le C\,\frac{\pi_\delta(l)}{\pi_\delta(2s)} .
\]
For the lower bound a successful center arm forces independent
short and outer arms, starting the latter in $[3s/4,s]$ with
rounding slack. For the upper bound glue the disk arm to a center
arm to $2s$ by a circuit between $5s/4$ and $7s/4$, using Harris
and RSW. The center ratios therefore give the asserted bounds on
$b_{\delta,\ve}$.

Finally, on the cutoff event each inner mark has a representative of
its open region within $2\ve$ for fine mesh. Use the site itself if
there is no singleton. Otherwise take a point just outside the
outermost singleton near its closest point to the mark, which is
within $\ve$ by the radius bound. The contours on this mesh are
finite and disjoint. The point can be chosen outside every singleton
with all retained bits unchanged. Passing to an incident open vertex
costs $O(\delta)$. Each representative must reach a fixed small
neighborhood boundary to meet a mate or the rim. In the polygon
version the crosscuts split the disk into regions before the interior
loops are inserted. Keep their sides at the rim runs as well as at
the marks, propagate signs from a known run, then join equal open
regions along the runs to the exposed partition. Cutting a path at
successive rim visits verifies this rule for arbitrary exterior joins.

Search from outside in the disjoint bands
$[\ve^{2/3},\ve^{1/3}]$ for open circuits $C_i$ about the marks.
These searches are clear of $B$. Failure at any mark is decreasing
and has probability $O(\ve^c)$ by \cite[Lemma~A.2]{Surface}.
The necessary short arms are increasing and independent across
boxes. Harris and the preceding arm bounds make the discarded
probability $O(\ve^{mx+c})$ in mesh limsup for the cutoff and
$O(a_\delta^m\ve^c)$ for the sites at sufficiently fine mesh.
This uses monotonicity only of failure and the necessary arms.

On success expose everything outside the circuits. Both tests require
the same exterior partition on the circuits and the other labels,
including the event $A$ when present. A singleton enclosing $C_i$
would contain the ball of radius $\ve^{2/3}/2$ and violate the cutoff,
and it would separate $C_i$ from every mate and the rim. All contours
surrounding the mark inside $C_i$ are singletons. Omitting them
places its representative at $C_i$, and interior detours cannot
change the connections among circuits. The independent interiors
therefore require exactly $Q_{C_i}$ or $S_{C_i}$, respectively.
Apply the relative comparison with $R=\ve^{3/4}$, multiply over
the marks and use the bounded normalized site mass from the short
arms. Adding the failure errors proves the lemma.
\end{proof}

The conversion has one common factor per inner mark. The open color
is required after the singleton coordinates are removed, so there is
no additional choice of sign. A common subsequence at continuity
thresholds, first in mesh and then in cutoff, suffices to use a single
finite positive limiting factor.
\section{Continuation for pure disk laws}\label{sec:kernel}

An exterior can test several chord bits together. Even at the last
chord it can assign unrelated values to the two ways the chord
disappears. We give an estimate uniform over such tests. The main
step is to launch a loop in an empty disk to determine one boundary
condition. A subtraction then reduces the other boundary conditions
to homogeneous ones.

\subsection{The kernel and its bounds}

Set $\kappa=6$ and $d=x=5/48$. In the unit disk take $N=2k$ distinct
cyclically labelled tips at angles $\vartheta$, with a noncrossing
interior pairing $\alpha$ and a direction on each pair. Use the pure
multiple $\mathrm{SLE}_6$ law and independent nested $\mathrm{CLE}_6$
fillings of its complementary components. At two tips use an ordinary
chord, at zero tips just the nested ensemble. We use the conventions of
\cite[\S4.1]{Sphere} and the laws of Ambrosio, Miller and Yuan
\cite[Definitions 1.2 and 1.5, Theorems 1.3 and 1.6(iv)]{AMY},
using the pairing assertion for $N\ge4$.

Keep the marks $p=(p_i)_{i=1}^m$, $m\ge1$, distinct in a
sufficiently small central disk, leaving room for a unit of radial
clock. Close each directed
chord by the counterclockwise rim arc from end to start. Record
its winding modulo two at each mark. For every subset of at least
two marks, including the full set when $m\ge2$, count the filling
loops with nonzero winding at precisely that subset, retaining
zero, odd or positive even. Let $J$ be a complex function bounded
by one on the \emph{whole formal set} of these records.
Write $L_i$ for the supremum of the conformal radii at $p_i$ on
its side of filling loops surrounding only $p_i$, with empty
supremum zero. This test excludes all chords. Define
\begin{equation}\label{kernel:cutoff}
 \lim_{\ve\downarrow0}\ve^{-md}
 \mathbb E^\alpha_\vartheta\!
   \left[J\prod_i\id_{\{L_i\le\ve a_i\}}\right]
 = c_6^m\prod_i a_i^d\,F_\alpha(J,\vartheta,p),
 \qquad c_6=\frac{-6\cos(4\pi/6)}{8\pi d}.
\end{equation}

\begin{proposition}[Pure disk estimate]\label{kernel:bound}
For $a_i$ in compact positive intervals the limit
\eqref{kernel:cutoff} exists. The kernel is continuous at separated
interior starts and transforms by $\prod_i|g'(p_i)|^d$ times the
kernel in the forward chart $g$. On compact separated central
patches the absolute normalized cutoff expectations are bounded by
$C\exp(CN^2)$, uniformly in the distinct angles. For one mark the
kernel is $\mathbb E^\alpha_\vartheta[J R_p^{-d}]$, where $R_p$ is
the conformal radius after drawing the chords. It extends
holomorphically in the two real coordinates near zero with a common
positive radius and the same bound.

For $m\ge2$ take $w_i$ in a compact separated family. Let $f_0$
map a simply connected domain containing a fixed ball about zero
and contained in a fixed larger ball conformally onto the disk,
with $f_0(0)=0$, $f_0'(0)>0$. Denote the ball bounds by $D$.
For large real $T$ and real $\theta$ put $a'_i=e^{-T+\ii\theta}w_i$.
Then
\begin{equation}\label{kernel:chart}
 e^{-mdT}\prod_i|f_0'(a'_i)|^d\,
 F_\alpha\big(J,\vartheta,(f_0(a'_i))_i\big)
\end{equation}
extends jointly in $T=X+\ii Y$, the twist and the real coordinates
of the shapes to
\[
 X>A_D+2\log(2+|Y|)
\]
and fixed small complex neighborhoods of the real parameters.
There its modulus is at most
\begin{equation}\label{kernel:cost}
 C_D\exp(CN^2+CX)(1+|Y|)^{N/2+4}.
\end{equation}
The coefficient of $N^2$ is independent of $D$.
\end{proposition}

\subsection{Local estimates from triangular sites}

We use the continuum arguments of \cite[\S\S4--6]{Sphere}.
We first supply the local estimates for \cite[Lemma 6.2]{Sphere}
and the support argument in its \S6.5. This will allow us to use
the disk results independently of the square-lattice approximation.

Take a nested ensemble without chords in the disk of radius ten.
Rescale the unit-disk construction of Camia and Newman
\cite[Theorem 5]{CN06}, with the loop matching in
\cite[Lemmas 5.4--5.5]{Nest}. Thus for critical
triangular sites with monochromatic exterior we can match ordered
loops above each fixed positive continuity threshold in diameter.
The polygonal interfaces of the linearly interpolated signs and
the hexagonal contours agree to within a mesh constant under
parametric matching through successive edge midpoints.

In a buffered interior box of radius $r$, an arm of either colour
from scale $s$ to $r$ costs at most $C(s/r)^d$ in mesh limsup.
Indeed an arm from the centre to $2s$ and a circuit between $s$
and $2s$ join such an arm to the centre. Harris's inequality and
RSW give the ratio bound from \cite[\S3.2 and Lemma A.4]{Surface},
allowing fixed slack in the radii. A traversing interface carries
both banks. By positive association the increasing and decreasing
arm events together cost at most $C(s/r)^{2d}$. In particular fixed
interior points almost surely miss all limiting traces, by first
testing loops of diameter bounded below and then sending $s$ to zero.

Suppose every surrounding loop contained in the box has conformal
radius at the centre at most $s$ on the side of the centre.
On the lattice take the outer bank of the outermost such loop.
It comes within $O(s)$ of the centre since distance to the boundary
is bounded by conformal radius. Its cluster must leave a slightly
cropped box, since otherwise its external contour would be a
further surrounding loop. If there is no loop use the cluster at
the centre. This gives cost $C(s/r)^d$. To transfer the witness
crop the box and enlarge $s$ first. Violations along a subsequence
would give loops of diameter bounded below with a limiting partner
avoiding the point and with stable winding. Their component radii
converge by kernel convergence, since compact connected neighborhoods
in the limiting component persist and every boundary point is
approached by traces.

We shall also use the following count estimate. If a shell has $D$
separated buffered bands of fixed ratio, the number $N'$ of new
tips in the partial exploration across it satisfies
\begin{equation}\label{kernel:tail}
 \mathbb P(N'\ge l)\le C_D\exp(-cD l^2).
\end{equation}
A retained incomplete segment of a loop gives two traversals,
and a portion from an old tip to a new one gives one. Count
disjoint parameter intervals, including repeated visits of the
same path. Strict passages across cropped levels persist under
loop matching. On the lattice trim each passage in the band from
its last departure at one rim to first arrival at the other.
Two or more such crosscuts partition that annulus into strips.
Follow the open parts of the triangles along a cut, joined through
the open parts of crossed edges. After cropping at the ends this
gives an open path within a mesh constant of the cut, in its
adjacent strip. At most two cuts use a strip and paths in different
strips use disjoint vertices. Thus at least half as many disjoint
open paths cross a slightly smaller band. The quadratic crossing
estimate of Aizenman \cite[\S3]{Aiz}, in the disjoint-path form
proved in \cite[proof of (4.1)]{Surface} by BK and RSW, gives the
bound in one band. Independence over the bands gives
\eqref{kernel:tail}, allowing a fixed number of spare bands for
distortion. Here $l,D$ and all scales are fixed before the mesh
limit.

The local costs multiply in disjoint buffered boxes and the
traversal costs multiply in separated concentric annuli. They
also hold conditionally as follows. Take generic concentric
$B_-\Subset B_+$ about zero of radii below $0.04$. Retain
maximal ordered segments avoiding $B_-$ and reaching outside
$B_+$, including complete exterior loops, forgetting affiliations
through $B_-$. For boxes with buffers strictly in $B_-$ the
lattice witnesses are independent of this lattice record, which
is readable off a slightly smaller ball. At generic positive
truncations the record converges by matching. Indeed there are
finitely many passages between separated levels and strict visits
bracket the retained times at nonextremal levels. Apply Fatou's
lemma against bounded nonnegative continuous functions of the
truncated record and exhaust it. This proves the conditional
inequalities almost surely. Rational choices with slack suffice,
using the quarter and distortion theorems to move a centre by a
small fraction of $s$ in the radius test.

Here is how these bounds apply to disks with tips. Use the
one-hole law in the original round disk
\cite[Definition 1.11, Theorem 1.12 and Lemma 3.18]{AMY}.
For a desired even count $n$ take $\max(1,n/2)$ distinct points
on the unit circle. In disjoint small neighborhoods force surrounding
circuits of opposite colours in separated annuli by RSW. The
intervening loops reach both sides of the circle with fixed slack
by winding. Hence two generic radii between $0.9$ and $1.1$ give
some count $M\ge\max(2,n)$ and some exterior pattern with positive
probability.

We now use the attainment argument of \cite[\S6.2]{Sphere}
inside this disk. Cycle the ends for a short time on survival to
place an adjacent pair close together and away from all others.
The positive angular heat kernel and bounded stopped convergence
give positive probability for a finite schedule. While the pairing
stays hidden, the likelihood ratios telescope to the final divided
by initial partition function ratios. The conditional mixture
therefore has the transported exterior. Join the close pair in a
small cap, an event of positive probability. Full-curve removal
\cite[Definition 4.18, Lemma 4.20 and Corollary 4.21]{FLPW}
splices the exterior and leaves a fresh mixture. Reduce to $n$ in
this way, then for $n>0$ use one surviving unit to reach any open
angular box. With the preparatory durations and cap thicknesses
each summing to less than $0.03$, the central conformal radius
exceeds $0.9 e^{-1.03}(1-0.03)$. Hence the preceding exterior
record detects success by following the ordered pieces from their
ports. An earlier entrance to the hidden ball would violate the
quarter theorem. Distortion puts a uniform small central patch
inside $B_-$. Condition the inequalities down to the successful
history, where the fresh law applies. This gives the three bounds
at dense starts for a fixed exterior per count, uniformly in $n$,
without a cost for the probability of the history.

For the descendant holes in \cite[\S6.5]{Sphere} apply full
removal in this same disk against the connected closed exterior
of each of a countable family of small polygons before choosing
one in the protected patch \cite[Lemma 3.2]{GMQ}. Old chords
continue to the parent rim. Thus inside the polygon the traces
reaching its exterior are accounted for by the exposed pieces
and the new chords. The mark components after those chords are
the full-removal components. Radial contraction of a lifted loop
gives zero index off its component away from its trace. This
identifies the relevant fillings almost surely. The conditional
law used for integration is still the partial exploration law,
with the actual matchings, as in \cite[Lemma 6.5]{Sphere}.

\subsection{Real data and one moving mark}

For $n=2k$ angles $\vartheta_j$ put
\[
 \beta=8/\kappa,\qquad
 W=\sum_{i<j}\log|e^{\ii\vartheta_i}-e^{\ii\vartheta_j}|,\qquad
 \dd\nu_n=e^{\beta W}\dd^n\vartheta,\qquad
 h_n=Z_\alpha e^{-\beta W/4},
\]
where $Z_\alpha$ is the pure partition function of
\cite[\S5.1]{Sphere}, with two-point value one here. Set $h_0=1$.
The preceding local arguments supply the hypotheses used for
\cite[Proposition 6.1, Lemmas 6.3--6.5 and \S6.6]{Sphere}
in a disk. We recall the consequences and how the two types of
bounds there arise.

After drawing the chords, isolate marks in disjoint
pseudohyperbolic balls in each component chart and expose fillings
meeting their complement, using \cite[Lemma 3.2]{GMQ}. Leave
one-mark components untouched. Write $T_i$ for the remaining
conformal radii. The first surrounding radius in units of the
initial one has lower tail asymptotic to $c_6 t^d$ at $t=0$
and bounded by $C t^d$ by Schramm, Sheffield and Wilson
\cite[Proposition 1, Theorem 1 and (4)--(5)]{SSW}.
The fixed-separation bound of \cite[Lemma 6.3]{Sphere}
on $\mathbb E\prod_i T_i^{-3d/2}$ gives uniform integrability
at fixed count. Each exposed singleton eventually fails.
Independence in the remaining domains proves \eqref{kernel:cutoff}
with
\[
 F_\alpha=\mathbb E^\alpha_\vartheta
 \left[J\,\id_{\{\text{no exposed filling singleton}\}}
       \prod_i T_i^{-d}\right].
\]
Contraction of lifted loops as above gives intrinsic radii, hence
the asserted covariance. For one mark $T_1=R_p$.
In this case \cite[Lemma 6.4]{Sphere} gives
\[
 \mathbb E^\alpha_\vartheta
 \left[\left(\frac{1-|p|^2}{R_p}\right)^\lambda\right]
 \le C_\lambda e^{C_\lambda k},\qquad 0<\lambda<1-\kappa/8=1/4,
\]
and the holomorphic bound of Proposition~\ref{kernel:bound}.
The moment uses the first-loss exponential bound with lowest
rate $1/4>d$. The displacement estimate uses the resolvent of the
angular operator shifted by $-d$ and one real unit of smoothing.
It applies to every function of the intrinsic bits.

For separations comparable to $r$ use one protected hole per
mark in \cite[\S6.5]{Sphere}. A singleton passing the cutoff
but leaving its small box has negligible normalized mass at
fixed separation, by the two-bank bound in that box and the
single-arm bounds in the others. The one-mark functionals on
the child bit lists contract successively against $J$ at cost
$C_D r^{-d}\exp(CN_i^2)$ per hole, where $N_i$ is its tip count.
Choose $D$ in \eqref{kernel:tail} larger than needed to integrate
the product. The only division to select a pure parent is by its
matching probability $\pi_{\alpha\mid\gamma}$ in the attained
mixture. By \cite[Lemma 5.1]{Sphere},
$\|h_n/\pi_{\alpha\mid\gamma}\|_{L^2(\nu_n)}\le e^{Cn^2}$.
Consequently, on slightly enlarged complex patches of the real
shape coordinates $u$ with $p=ru$,
\begin{equation}\label{kernel:initial}
 \left\|h_n\sup_{u,J}|r^{md}F_\alpha(J,\vartheta,ru)|
 \right\|_{L^2(\nu_n)}\le C e^{Cn^2}.
\end{equation}
Here $r$ is real. The extension from dense starts uses continuous
smoothed cutoffs and then normal families, as in the proof of
\cite[Proposition 6.1]{Sphere}. That proof gives continuity and
the pointwise real estimate by running one unit first, enlarging
smoothed tolerances to dominate the hard cutoff.

We use also the stopped real identities in
\cite[Propositions 4.2 and 5.4, \S6.6]{Sphere}. The clock is
the logarithm of the derivative at zero of the normalized forward
chart. On losing an adjacent pair, insert a constant bit across the
protected patch, zero for collapse of the closing arc and one for
collapse of its complement. This restricts the formal table at
norm cost one. In the retained component the forward chart $g$
acts with factor $\prod_i |g'(p_i)|^d$. The chart and angles are
kept together throughout.

\subsection{Launching an actual loop}

Let $m\ge2$, write $H=\{1,\ldots,m\}$ and let $\mathcal F$ be
the filling counts. Write $E(A)$ for the empty kernel on a table
$A(\mathcal F)$ and $Q(J)$ for the two-tip kernel. In the coordinate
counting $H$, expand $A$ in $0^a,1,(-1)^a$, with $0^0=1$.
If the three entries are $a_0,a_o,a_e$, the coefficients are
$a_0-a_e,(a_o+a_e)/2,(a_e-a_o)/2$. The sum of their sup norms
is at most four. Work first with one component, so
$A(\mathcal F+1_H)=\omega A(\mathcal F)$ for $\omega=0,1,-1$.
For chord bit set $b$ put
\[
 L(A)(b,\mathcal F)=
 \begin{cases}
 A(\mathcal F)&b=\varnothing,\\
 0&|b|=1,\\
 A(\mathcal F+1_b)&|b|\ge2.
 \end{cases}
\]
Only this auxiliary chord completes a genuine filling loop.
An original chord retains its bit also when $|b|=1$.

For a chord directed from the active to the trailing end use the
counterclockwise gap $s\in(0,2\pi)$ from the trailing end to the
active end and lifted midpoint $y$ modulo $2\pi$. For any $J$ put
$J_0=J(\varnothing,\cdot)$ and $J_1=J(H,\cdot)$. Then $Q(J)$
has wall values $E(J_0),E(J_1)$. Indeed, grow from either end
until a wall or a small clock $h$, as in \cite[\S4.6]{Sphere}.
With
\[
 b_0=1-4/\kappa,\quad \mu(s)=\sin^{2b_0}(s/2),\quad
 \delta=\tfrac12-b_0=\tfrac16,\qquad
 S(s)=\int_0^s \mu(v)^{-1}\,\dd v
\]
the gap generator is $(\kappa/2)\mu^{-1}\partial_s\mu\partial_s$.
The scale $S$ gives vanishing probability of reaching the opposite
wall first as the gap approaches an end. The mean exit time also
vanishes, by integrating the equation $(\mu u')'=-2\mu/\kappa$
with zero end values. Use the compact real bounds and continuity,
then take $h\downarrow0$ since the chart is $O(h)$ from the identity
on protected compacts.

Write $Q=Q(L(A))$. Its values are $E(A),\omega E(A)$.
Launch at an arbitrary rim point $y_0$. Let $(X_h,Y_h)$ be the
gap and midpoint and $\tau$ the first enclosing return. With
$W_v=\prod_i |g_v'(p_i)|^d$ the identity is
\begin{equation}\label{kernel:launch}
 \begin{aligned}
 E(A,p)={}&\mathbb E\big[\id_{\{\tau>h\}} W_h\,
           Q(X_h,Y_h,g_h p)\big]\\
 &+\mathbb E\big[\id_{\{\tau\le h\}}W_\tau\,
                         \omega E(A,g_\tau p)\big].
 \end{aligned}
\end{equation}
Use the positive open-piece stop of \cite[Proposition 4.4,
\S\S4.6 and 6.6]{Sphere}. Complete the actual loop before
testing singletons. A passing singleton of this piece reaches the
fresh rim, so its normalized mass vanishes by the two-bank estimate.
All other completions have exactly the displayed rule $L(A)$,
since discarded small pieces have zero bit on the patch. Remove
the cutoff at a fixed splice by the zero- and two-tip bounds.
Returns to zero leave $A$ unchanged. Truncate the number of splices,
then remove the truncation using nonaccumulation, the bound on the
composite derivative and compact real bounds. On survival the gap
is interior at the deterministic horizon, so the small overshoot
in that construction can go to zero by continuity.

For angles $\vartheta_j$ put
\[
 k_\vartheta(z)=\frac1n\sum_{j=1}^n
  \frac{1+z e^{-\ii\vartheta_j}}{1-z e^{-\ii\vartheta_j}},
 \qquad V_i=p_i k_\vartheta(p_i),\qquad
 D_p=d\sum_i\Re[k_\vartheta(p_i)+p_i k_\vartheta'(p_i)] .
\]
Identify a mark velocity with its two real components.
In the two-tip case the two angles are $y\pm s/2$. Averaging
the two one-end equations cancels the mixed derivative and midpoint
drift. For any $Q(J)$ we get, weakly in free mark coordinates,
\[
 A_c Q=\sum_i V_i\cdot\nabla_{p_i}Q+D_p Q,\qquad
 A_c=-\frac\kappa2\mu^{-1}\partial_s\mu\partial_s
       -\frac\kappa8\partial_y^2 .
\]
As in \cite[\S8.2]{Sphere}, test the marks against a smooth
compactly supported density $\varphi$, denoting integration by a
subscript. Rotation transfers $y$ derivatives to $\varphi$. Thus
$(\mu Q_{\varphi,s})'=\mu O_\varphi(1)$, with prime denoting
$\partial_s$. At zero we have
\begin{equation}\label{kernel:flux}
 Q_\varphi(s,y)=E(J_0)_\varphi+c_\varphi(y)S(s)+O_\varphi(s^2).
\end{equation}
The integration constants are smooth in $y$ by two interior
interval averages. The analogous expansion holds at $2\pi$.

For $J=L(A)$ the flux $c_\varphi$ vanishes. Indeed transport
$\varphi$ with the actual chart and weights in \eqref{kernel:launch}.
Its $L^1$ change is $O_\varphi(h)$. Before reset put
$Z_h=\sin^2(X_{h\wedge\tau}/4)$, taking value one on return.
Its drift until stopping is $(\kappa/8)(1-\delta)(1-2Z_h)$ and
the drift of its square is $O(Z_h)$. Thus
\[
 \mathbb E Z_h\sim(\kappa/8)(1-\delta)h,\qquad
 \mathbb E Z_h^2=O(h^2),\qquad \mathbb P(\tau\le h)=O(h^2).
\]
The second moment inequality gives
$\mathbb E[\id_{\{\tau>h\}}S(X_h)]\gtrsim h^\delta$.
On survival the second moments of $X_h$ and $S(X_h)$ are
$O(h)$ and $O(h^{2\delta})$, respectively, by
$S(s)\le C s^{2\delta}$ and concavity. Since $Y_h$ tends to $y_0$
in probability, Cauchy--Schwarz replaces $c_\varphi(Y_h)$ by
$c_\varphi(y_0)$ in the flux term at cost $o(h^\delta)$.
Insert \eqref{kernel:flux} in \eqref{kernel:launch} and cancel
$E(A)_\varphi$. This gives $c_\varphi(y_0)=0$ at every launch point.

Pin $p_1$ at zero with a radial mollifier. The derivative of this
mollifier in the mark divergence costs bounded $L^1$ norm because
$V_1=O(|p_1|)$. Rotation acts only on the remaining test. Thus
the remainders and flux bounds at both walls are uniform. The
divergence integrates to zero against the value frozen at $p_1=0$,
with vanishing error by interior continuity. Keep the direction of
$p_2$ free until changing variables to depth, shapes and midpoint
relative to that direction. The volume Jacobian is nonsingular
at positive separation, so the wall statements persist for arbitrary
smooth tangential tests.

\subsection{Homogeneous boundary conditions for general tables}

Use $p_i=r u_i$, $r=e^{-T}$, $u_1=0,u_2=1$ and include $r^{md}$
in all values. Write $u$ for the free shape coordinates and put
\[
 P+\ii I=k_\vartheta(r),\qquad
 M=D_p-mdP,\qquad B_i=u_i[k_\vartheta(ru_i)-k_\vartheta(r)] .
\]
The logarithmic velocity of the second mark is $P+\ii I$,
so depth decreases at speed $P$ and the compensating rotation
has speed $-I$. Thus the open equation is $\mathcal LQ=0$ with
\[
 \mathcal L=P\partial_T+A_c+I\partial_y-M-B\cdot\nabla_u.
\]
The interchange $\mathcal R f(s,y)=f(2\pi-s,y+\pi)$ commutes with
$\mathcal L$ since the two tips enter symmetrically. It commutes
also with common disk automorphisms and their density changes.
Denote reflection (zero weighted flux) by $\mathrm N$ and zero
value by $\mathrm D$, listing the near end first.

For $Q=Q(L(A))$ with $\omega=0$ we have $\mathrm{ND}$.
For $\omega=\pm1$ put $c=\cos(s/2)$ and set
\[
 D_A=\tfrac12(Q-\omega\mathcal R Q),\qquad
 N_A=\tfrac12(Q+\omega\mathcal R Q)+cD_A .
\]
Then
\begin{equation}\label{kernel:split}
 \begin{aligned}
 \mathcal L D_A&=0 &&(\mathrm{DD}),\\
 \mathcal L N_A&=[A_c,c]D_A &&(\mathrm{NN}),\qquad
 Q=N_A+(1-c)D_A .
 \end{aligned}
\end{equation}
Indeed $D_A$ vanishes at both ends. Near zero $N_A=Q-(1-c)D_A$
has the flux of $Q$, and near $2\pi$ it equals
$\omega\mathcal RQ+(1+c)D_A$ with the flux of $\omega\mathcal RQ$.
The quadratic zeros and \eqref{kernel:flux} justify both statements.
We need only the reflecting condition at zero for the launched
table. The near value of $N_A$, or of the $\mathrm{ND}$ solution,
recovers $E(A)$.

Finally put $\chi_0=(1+c)/2$, $\chi_1=(1-c)/2$ and
$Q_j=Q(L(J_j))$ by summing the three components. For arbitrary $J$,
\begin{equation}\label{kernel:general}
 \begin{aligned}
 U_J&=Q(J)-\chi_0 Q_0-\chi_1\mathcal RQ_1,\\
 \mathcal L U_J&=-[A_c,\chi_0]Q_0-[A_c,\chi_1]\mathcal RQ_1
                                      \qquad(\mathrm{DD}).
 \end{aligned}
\end{equation}
At the far wall $\mathcal RQ_1$ has exactly the required value
$E(J_1)$. Thus two successive source terms suffice for every
table, with a bounded total cost in the changes of basis.

\subsection{Angular estimates}

Use the energy realizations in $L^2(\mu\,\dd s\,\dd y)$.
For $\mathrm{NN}$ and $\mathrm{ND}$ the graph bounds are
\cite[Lemma 5.8]{Sphere}. For $\mathrm{DD}$ write
$t=\sin^2(s/4)$ and $q=t(1-t)$. The measure in $t$ is proportional
to $q^{-\delta}\dd t$. For the gap part $B_c$ of $A_c$,
\[
 q^{-\delta}B_c q^\delta
  =\frac{\kappa\delta}{4}
    -\frac\kappa8\big[q\partial_t^2+(1+\delta)q'\partial_t\big].
\]
Hence $q^\delta$ times the orthogonal polynomials for
$q^\delta\dd t$ form a complete eigenbasis. They have zero value
and bounded weighted flux at both ends, so integration by parts
against the zero-value form domain has no boundary term. Tensor
with circle modes to obtain a core. Positivity and separation give
graph bounds on each summand, the first derivatives and the mixed
derivative, the last by the product of the two form energies on
each mode.

For a small real change of centre $\phi_\zeta(z)=(z-\zeta)/
(1-\bar\zeta z)$ the common angular map has normal component
$\ell a+O(|\zeta|a^3)$ in inward distance $a$ at either wall.
The midpoint has normal derivative $O(|\zeta|a)$. Thus the singular
drift in the conjugated gap operator has leading coefficient
$\ell^{-2}$ times the old singular drift, the same factor as
the normal second derivative. Their combination is controlled
by $B_c$, and the remaining terms by the derivative estimates
above, as in \cite[\S5.6]{Sphere}. Inverse composition preserves
the zero values on the core. Closure gives the same holomorphic
graph perturbation of size $O(|\zeta|)$ for $\mathrm{DD}$.
Smooth multipliers symmetric in the two angles have zero normal
derivative at both walls.

For $f=c,\chi_0,\chi_1$ the new sources use
\[
 [A_c,f]v=-\frac\kappa2
 \big\{2f'\partial_s v+[f''+b_0\cot(s/2) f']v\big\}.
\]
The coefficient in brackets is analytic through the ends. In the
bilinear pairing the commutator has transpose $-[A_c,f]$, since
$\mu f'$ tends to zero and the weak expansions are bounded.
Thus the source maps lower $L^2$ to the dual of the receiving
graph even with different end conditions. Integrating each diagonal
equation against its own core is legitimate by the matching
value or flux conditions. Under density pullback by a common map
$G$ the transposed commutator acts on a test composed with $G^{-1}$
and the result is composed back with $G$. The inverse first
derivative matrix and the regular coefficient $f'\cot(s/2)$ at
the transformed gap give uniform holomorphic bounds.
The interchange $\mathcal R$ is an $L^2$ isometry.

For $n=2k\ge4$ let $U_n=h_n r^{md} F_\alpha$ and use
\cite[\S\S5.2--5.5 and 8.3]{Sphere}. With
\[
 H_n=-\frac{\kappa}{2n}
   (\Delta+\beta\nabla W\cdot\nabla)
   +\frac{16k^2-(\kappa-4)^2}{8\kappa}
\]
the weak equation is
\begin{equation}\label{kernel:many}
 P\partial_T U_n=-H_n U_n-I\sum_j\partial_{\vartheta_j}U_n+
 M U_n+B\cdot\nabla_u U_n+\sum_i B_{n,i}U_{n-2}^{J_i}.
\end{equation}
Here the sum is over paired adjacent losses and $J_i$ is the
restricted table. The transposed slot $B_{n,i}^*$ integrates the
test with a repeated angle $v$ inserted in the prescribed gap,
against
\[
 \frac{\kappa(\beta-1)}{n}
 \prod_{j=1}^{n-2}|e^{\ii v}-e^{\ii\vartheta_j}|^{3\beta/2}\,\dd v
\]
in the surviving coordinates. The derivation of \eqref{kernel:many}
pairs the real stopped law with $h_n$ times an eigenpolynomial.
This cancels the starting denominator in both survival and exit.
The absolute trace estimate \cite[Lemma 5.5]{Sphere} and the
$h_n/\pi_{\alpha\mid\gamma}$ bound permit cutoff removal at fixed
short time. A transported mark test changes by $O(h)$ on exit
and hence contributes $O(h^2)$ in the integrated exit correction.
On survival its derivative gives the mark velocities and $D_p$.
This argument uses only the restrictions of $J$. At $n=4$ supply
the two-tip value from \eqref{kernel:split}--\eqref{kernel:general}
with its factor $h_2$.

\subsection{Complex depth and the empty trace}

We detail the estimates for the enlarged system in the two
evolutions of \cite[Lemma 8.3]{Sphere}. Write $H$ for a diagonal
operator $H_n$ or $A_c$, $\mathcal H$ for its angular space and
$\mathcal G$ for its graph with norm $\|(1+H)v\|_2$. Along
$T+vZ$, $0\le v\le1$, $1/2<\Re Z<4$, divide by $P$ first
and pull each unknown back as a density by
$g_v=\operatorname{Rot}_{v\xi}\phi_{v\zeta}$. Use its own reference
measure at each count. Continue the coefficients in the real
components of the displacement. In the four-tip source the
transported two-tip density $u_2$ enters as
\[
 \frac{J_{\nu_2}}{J_\mu}\frac{h_2(G)}{h_2}\,h_2 u_2,
\]
where the $J$'s here denote relative Jacobians. Both ratios are
bounded and $h_2^2\dd\nu_2$ is a constant multiple of the two-tip
measure.

Set $\mathcal X=L^2([0,1],\mathcal H)$,
$\mathcal Y=L^2([0,1],\mathcal G^*)$. The perturbation of
$\partial_v+ZH$ on the same unknown, excluding shape transport,
has norm from $\mathcal X$ to $\mathcal Y$ at most
\[
 C\big[|Z|(e^{-\Re T}+|\zeta|)+|\xi|+|\zeta|\big].
\]
Indeed $P-1,I,M,B$ are $O(e^{-\Re T})$ on enlarged shape disks,
using the same exponential in the two reflected coordinate
systems. First and diagonal second angular derivatives gain $1/n$
by the average defining $k_\vartheta$. Differences of first
derivatives gain the corresponding chord distance, cancelling the
cotangent poles. Thus the graph estimates of
\cite[Lemmas 5.7--5.8]{Sphere} and their extensions above apply.
Shape transport costs $C|Z|e^{-\Re T}$ in $\mathcal X$ before
differentiation. Each lower source costs $|Z|e^{Cn}$ from the
maximum lower $\mathcal X$ norm to $\mathcal Y$, including
\eqref{kernel:split} and \eqref{kernel:general} by the commutator
bound.

Weight both spaces by $e^{-Lv}$ with $L\ge0$. At eigenvalue
$\lambda$ the forward convolution kernel has weighted integral
at most $\min(1,(L+\lambda\Re Z)^{-1})$, taking one at zero
denominator. Thus convolution costs at most three from
$\mathcal Y$ to $\mathcal X$ and at most $1/L$ within
$\mathcal X$ for $L>0$. Keep the displayed perturbation below
$1/6$ and invert it after convolution at cost two. For $j>0$
shape derivatives split a fixed radius loss equally and take
$L=j$. The factor $j$ per Cauchy derivative cancels and removal
of the weight costs $e^j$ once. For $j=0$ use $L=0$.

A descending chain from $n\ge2$ has at most $n/2-1$ paired
losses and two further source steps. The sum of its counts is
$O(n^2)$ and there are at most $2^{j+n/2+1}$ interlacings with
$j$ derivatives. Each chain ends at one datum of
\eqref{kernel:initial}. For $|Z|e^{-\Re T}$ sufficiently small
the geometric sum gives the integrated $\mathcal X$ bound
\[
 C e^{Cn^2+C\Re T}(1+|Z|)^{n/2+1}.
\]
The same geometric tail at zero data gives uniqueness in successive
levels of the system. On real patches the weak equations tested
on eigenmodes give this variation formula, by interior continuity
for the initial trace and \eqref{kernel:initial} for shape
differentiation. Hence the constructed solution agrees with the
real one.

The holomorphic endpoint at first lies in $\mathcal G^*$.
Take $Z$ near $3/2+\ii Y$, initially without motion. The value
at fraction $v$ agrees with the endpoint for duration $vZ$ by
real uniqueness and continuation. A fixed disk about $Z$ dilated
by $v$ covers a smaller fixed disk for
$1-c_1/(1+|Z|)<v<1$. Apply submean on finite spectral
projections and average over this interval. The integrated
estimate gives an $\mathcal H$ endpoint at extra cost
$C(1+|Z|)^{1/2}$ on exhausting the projections. Restart for
duration near $3/2$ with small common rotation and displacement.
Their disks now have fixed radii, and submean in the duration
and motion parameters uses a fixed interval of $v$. Undo density
Jacobians and $h_n$ ratios once at cost $e^{Cn^2}$. On smaller
parameter disks absolute summation of the Cauchy series gives
the same angular bound for the pointwise parameter supremum.
The two durations enter through their sum by equality on real
rectangles and uniqueness on connected fibres of addition, using
convex symmetric duration domains. Overlapping sums at different
real anchors meet the real axis. Taking the real anchor $X-3$
gives the claimed logarithmic domain with fixed slack.

For the empty value set the motion to zero at the endpoint.
At each homogeneous $\mathrm{DD}$ or $\mathrm{ND}$ level the
equation expresses $A_c$ of the solution through depth, rotation
and shape derivatives and bounded multiplication. Fixed Cauchy
radii bound these in $\mathcal H$, hence eigenmode testing puts
the solution in its graph. The additional source at the
$\mathrm{NN}$ level is now in $\mathcal H$ by the graph bound
on $D_A$. Thus $N_A$ has the same graph estimate. Since
$\int_0^{2\pi}\mu^{-1}<\infty$, weighted Cauchy--Schwarz from an
interior slice to zero, averaged over that slice, bounds the
$L^2_y$ trace by the form norm. Its mean gives the empty value
by the real wall identity and continuation, also for an initially
empty disk.

\subsection{One real unit before continuation}

To finish Proposition~\ref{kernel:bound}, start from the prescribed
angles and run one real unit about zero, stopping at exhaustion.
The history law is independent of the positions in the protected
ball. The composite chart $f$ including $f_0$ has uniform Taylor
bounds near zero and derivative bounded away from zero for fixed
$D$, by distortion and the clock bound. Put $p_i=f(a'_i)$,
$\zeta=p_1$ and $q_i=\phi_\zeta(p_i)$. In the original and the
reflected systems write
\[
 q_2=e^{-T}L_+,\qquad q_2^{\rm ref}=e^{-T}L_- .
\]
The leading factors on real data are $f'(0)e^{\ii\theta}(w_2-w_1)$
and its conjugate. They are bounded away from zero by separation.
Use local logarithms conjugate on the real slice. As in
\cite[\S8.5]{Sphere} the centred depth and rotation are
\[
 T'=T-\tfrac12(\log L_++\log L_-),\qquad
 \xi=-\frac{\log L_+-\log L_-}{2\ii}.
\]
The rotation has no drift in $Y$. The ratios $q_i/q_2$ stay in
fixed shape patches, and the conversion per mark from the centred
answer to \eqref{kernel:chart} is the bounded continuation of
\[
 \left(\frac{e^{-T}|f'(a'_i)|\,|\phi_\zeta'(p_i)|}{|q_2|}\right)^d .
\]
For fixed $D$ cover the bounded depth shifts and real rotations
by finitely many patches. Fixed rotations preserve the angular
weights. Increase $A_D$ to keep the small complex shifts inside
the available disks.

The chart and angles can be correlated. Take the angular norm of
the pointwise parameter supremum on this cover before integrating.
One simultaneous version agrees on a countable dense real set,
hence everywhere real by interior continuity. For each ordered
loss history ending at $n>0$ the angular marginal is
$h_n p_n\,\dd\nu_n$ with
$\sum_{\rm histories}\|p_n\|_2\le e^{CN^2}$, including all
positive counts \cite[Proposition 5.6]{Sphere}.
Cauchy--Schwarz uses exactly the factor $h_n$ of the weighted
estimate, using $h_2^2\dd\nu_2$ at two tips. The exhausted histories
have total mass at most one and use the empty trace. If needed
the supremum over formal tables can be taken inside the angular
norm by summing at most $2^{mN/2}3^{2^m}$ atoms. Bounded shifts
can cost a further $C_D^N$, absorbed by $C'_D e^{N^2}$.
These estimates give \eqref{kernel:cost} with the stated order of
choices and complete the proof.\hfill$\square$
\section{Reading the exterior before drawing the chords}\label{sec:cut}

The reduction in Section~\ref{sec:observer} leaves us a planar
partition tested together with crossings of an annulus $B$. To apply
Section~\ref{sec:kernel} we need to know when these crossings can be
read. We expose portions of loops outside a small disk and sample
the pairing of the ends inside. This determines the cycles and hence
the colours along the exposed paths. We will show that it also
determines the crossing tests. We can then draw the paths realising
the pairing with their original pure law.

\subsection{The estimate for an observed event}

Take $p$ disjoint anchor disks with separated closures in $B$ as in
Section~\ref{sec:observer}. Let $A$ be an atom of finitely many generic
polygonal quad tests compactly in $B$, requiring the witnesses for
each anchor. These certify two surrounding open circuits, one strictly
inside the disk and one strictly outside, joined by an open path.
As in that construction, the template at each anchor fits with room
in an axis-parallel square compactly in $B$.
Write $\Pi$ for an exact partition of the $m$ inner labels and the
$p$ anchors. Each inner label must have a mate. An anchor may be
alone. In the whole plane define
\begin{equation}\label{cut:plane}
 G_{A,\Pi}(T,\theta)=
 \ep^{-mdT}\lim_{\delta\downarrow0}
 \frac{\mathbb P_\delta(A,\ \text{partition}=\Pi)}
      {\pi_\delta(1)^m},
 \qquad d=x.
\end{equation}
Here the points $\ep^{-T+\ii\theta}w_i$ are represented by sites,
and the open sites meeting each anchor disk are wired together.
The normalising probability $\pi_\delta(1)$ is for a centre arm to
distance one. We also use the version with a single site varying
near a fixed centre, in its two real coordinates, without the
factor $\ep^{-mdT}$.

\begin{proposition}[Continuation with an annular observation]\label{cut:bound}
For a fixed band and inner shape there are $L,C,\eta>0$ such that,
writing $T=X+\ii Y$, the values in \eqref{cut:plane} admit a joint
holomorphic extension to
\begin{equation}\label{cut:domain}
 X>L+2\log(2+|Y|),\qquad |\operatorname{Im}\theta|<\eta .
\end{equation}
On this domain the extension is periodic in $\theta$ and satisfies
\begin{equation}\label{cut:growth}
 |G_{A,\Pi}(T,\theta)|\le
 C\mathbb P(A)\exp\!\big(CX+C\log^2(2+|Y|)\big).
\end{equation}
For a single varying site there is a complex neighbourhood of its
centre in the two coordinates with bound $C\mathbb P(A)$.
The domains and constants are independent of $A,p,\Pi$ and the anchor
placements. These assertions apply to generic choices for any
prescribed countable list of real data, including finite lists.

For the surface scalar $F$ of Theorem~\ref{thm:scalar} the same
late domain and estimate hold with suitable constants and with
$\mathbb P(A)$ replaced by one. The extension also covers a tube
$\operatorname{dist}(T,[0,\infty))<\eta$ with the same twist strip,
after decreasing $\eta$, and satisfies the bound there with $X$
replaced by $\max(X,0)$. The single-site neighbourhoods and bounds for
surface densities in fixed frames are uniform on compact separated
patches with fixed chart margins.
\end{proposition}

The factor $\mathbb P(A)$ allows summation over arbitrarily fine
quad algebras. This will also let us interpolate the finite lists
used for the norm estimate in Theorem~\ref{thm:norm}. The empty
inner configuration has constant dependence on $T,\theta$, so
we take $m\ge1$.

Choose a countable generating family of polygonal quads with generic
sides in $B$. One can perturb the sides within any open set of the
quad topology, and the finite witness templates have room for these
perturbations. Work on a countable dense set of the real parameters,
adjoining any desired finite list. Use generic anchor radii in the
witness windows jointly for this set. The planar
reduction~\ref{observer:reduction} in Section~\ref{sec:observer} gives
\eqref{cut:plane} with the weight $\id_A$. Indeed at fixed generic
inner disk radii the network approximation gives the joint limit
with the quad tests. Then the circuit comparison with the site
experiment gives the limit as the inner disks shrink, with precisely
the denominators in \eqref{cut:plane}. These are pointwise real
identifications.

Use a round disk of large radius $M$ with monochromatic closed
exterior. Couple its sites to those of the whole plane. An enclosing
closed circuit between $B$ and the outer boundary makes the two
partition tests agree. The probability of missing such a circuit is
$o_M(1)$ by independent Russo--Seymour--Welsh trials. For either
partition test to succeed we need $A$ and an open arm from each
site in disjoint boxes inside the hole of $B$. All these events
and the circuit failure use disjoint regions. The normalisers and
the incoming factor absorb the arm costs in mesh limsup, by the
centre estimate of \cite[Appendix~A.1]{Surface} applied in boxes of
radii proportional to $\ep^{-T}$. Thus the error after normalisation
is at most $o_M(1)\mathbb P(A)$ up to a fixed constant. For one
moving site use a box of fixed radius. We shall identify the needed
values in the round disks along common subsequences.

\subsection{The partial exploration and the quad tests}

In the round disk use the matched convergence of the percolation
interfaces to nested $\mathrm{CLE}_6$ as in Section~\ref{sec:kernel}
and \cite[Lemma~5.5]{Nest}. Choose two generic concentric open disks
$U\Subset V_0$ well inside the hole of $B$. Leave room for $D$
separated annuli of fixed ratio with buffers between their rims.
The moving points will be deep inside $U$. We can take $D$ large
by decreasing the radius of $U$ and then restricting the movements.

Keep the maximal exterior segments avoiding $U$ and visiting the
exterior of $\overline V_0$, with their order along each segment,
and the complete loops so revealed. Write $W$ for the remaining
component containing $U$, and $n$ for the number of tips. Each
incomplete segment contributes two tips, with repeated passages of
a loop counted separately. The number is finite by local finiteness
and uniform continuity. We have $U\subset W\subset V_0$. Indeed, almost surely every rational point strictly outside the outer disk is surrounded by a small complete loop there, as in \cite[Section~6]{Sphere}. An open component protruding beyond the disk would contain such a point. Use
$f:W\to\mathbb D$ with $f(0)=0$ and $f'(0)>0$.

This is the nested exploration of Ambrosio, Miller and Yuan
\cite[v3, Definition~1.11, Theorem~1.12 and Lemma~3.18]{AMY}
in the original round disk. Given this exploration, sample the
interior pairing $\alpha$ of the distinct prime ends with its
actual conditional probabilities. Denote by $\mathcal R$ the
record including $\alpha$. In the chart $f$ the remaining law in
$W$ given $\mathcal R$ is the pure chord law with independent
nested fillings \cite[v3, Definition~1.5 and Theorem~1.6(iv)]{AMY}.
At $n=0$ it is ordinary nested $\mathrm{CLE}_6$. The pairing tells
us which segments belong to the same cycle.

\begin{lemma}\label{cut:read}
The lattice quad bits defining $A$ converge jointly with the matched
loops to functions of $\mathcal R$.
\end{lemma}

\begin{proof}
We first give two facts about the contour traces on the lines used
for the tests. Work with a countable collection of generic lines
including the sides and a dense family of auxiliary lines. Almost
surely there is no one-sided tangency on such a line. For a given
projection of a continuous path its local extremal values form a
countable set, by taking extrema over rational subintervals, so
generic translations suffice. Deterministic vertices are avoided by
the arm estimate.

There are also no double visits on these lines, counting visits by
distinct loops as well. Fix a lower bound $h>0$ for the diameters of
the two intervening pieces, or of the two loops. Cover a bounded
line segment in the interior by $O(1/s)$ balls of radius $s$.
Two visits at a point force four interface traversals from scale
$2s$ to a fixed small distance depending on $h$ and the available
margin in matched polygonal approximations. Use strict margins and
trim each traversal from last departure to first arrival.

Here we need alternating colours. Take \emph{all} the through
crosscuts of the annulus and order them around the inner rim. A
return to this rim cuts off an interval containing no through
endpoint, since its cap cannot contain a path to the other rim.
Thus each gap between successive through endpoints contains an even
number of return endpoints. Crossing each endpoint changes sign.
It follows that the banks facing one another across a gap agree
and that the strip colours alternate. Following the banks after a
small crop at each end gives disjoint alternating lattice arms.
Indeed a bank follows the incident monochromatic portions of the
triangles, joined across crossed edges, and distinct strips give
disjoint paths away from the ends. The four-arm bound is $o(s)$
in mesh limsup \cite[Assumption~1.1, (1.3) and Appendix~B]{SS}.
The line covering, followed by a countable union over $h$ and
segments, proves the assertion.

\paragraph{Recovering the bank colours.}
Orient each cycle coherently, using $\alpha$. All winding numbers
tested outside $\overline V_0$ can be computed by replacing the
missing paths by any paths in $\overline V_0$ with the prescribed
endpoints and directions. We explain why these winding numbers
suffice even though the limiting curves may touch themselves.

For a loop seen in the open observation region take a crossing of
an auxiliary line there, and a subarc in a small ball disjoint
from $\overline V_0$ with endpoints strictly on opposite sides of
the line. Its compact set of line contacts is disjoint from that of
the complementary arc by the no-double-visit assertion. Cover the
first set by finitely many disjoint intervals on the line with
closures in the ball avoiding the second set and endpoints off the
trace. In sufficiently close transverse polygonal approximations
the subarc crosses these intervals an odd number of times in total,
and the complementary arc misses them. Some interval therefore has
endpoints of different winding parity. The sign of a nonzero winding
determines the sense of traversal of the approximating Jordan loop.
This argument works for a nonisolated line contact.

At the selected crossing point on the trace, count the other loops
with nonzero winding there. In the approximations a loop enclosing
a point of the selected contour encloses the whole contour, by
disjointness. Only loops of diameter bounded below can therefore
contribute to its ancestor count. Their windings stabilise at
the chosen crossing since none visits it. Starting with the closed
background, the colour changes across each ancestor. Its parity
and the sense of traversal determine the two directed bank colours.
All these choices can be made with countable tests, using rational
subintervals and boxes and winding tests off the traces for the
traversal signs.

\paragraph{Deciding a quad.}
In a polygonal approximation inspect the interface excursions in the
quad. An excursion between opposite sides gives crossings of both
colours in its direction along its two banks. This decides the
requested open crossing, using exclusion by a transverse closed
crossing. Otherwise each excursion cuts off a cap on one side or
at one corner. The cap intervals on the boundary are disjoint or
nested by nonintersection, since each contains at most one corner
and two such intervals cannot cover the boundary. Removing the
maximal caps leaves a central face touching all four sides. Indeed
the finitely many disjoint maximal intervals leave a gap on each
side, and interior loops only remove interior disks from the face.
Its colour decides the crossing. Read this colour on the bank
facing away from a chosen corner on the outermost cap cutting off
that corner.

Such a cap persists at positive scale almost surely. At some small
scale about the corner there are surrounding circuits of opposite
colours in separate annuli, by independent trials and the crossing
bounds. The intervening surrounding contour persists by matching
and winding. In the wedge at the corner it must have an excursion
between the incident sides, as follows by lifting the argument
about the corner. A cap containing this excursion has span bounded
below. Opposite-side excursions also have a positive minimum span.

Only finitely many excursions above any fixed positive span need
be considered. At generic cutoffs they stabilise under matching.
An interior subarc persists and strict exterior visits bracket its
ends. Conversely, a subsequential limit of excursions of positive
minimum span cannot touch a side at an interior time, since this
would give a tangency or a vertex hit. Endpoint order is stable by
the absence of ties. This proves stability of the decisions just
described, including the bank read at the maximal corner cap. For
the mesh convention one can squeeze the crossings between slightly
perturbed generic quads in the two directions and use fixed-quad
continuity \cite[Corollary~5.2]{SS}. All segments used in the
decision lie in the exposed region, and their bank colours have
been recovered using $\mathcal R$. The argument applies jointly
to the finite list.
\end{proof}

\subsection{From sites to a test on the pure disk}

For real data write $\lambda=\ep^{-mdT}$, or $\lambda=1$ in the
one-site displacement problem. We describe the round-disk integral
that replaces \eqref{cut:plane}. Throughout this identification we
fix the real arrangement first. All distances between distinct marks
and from marks to the rims are then positive.

\paragraph{The partition on a mesh.}
For a contour use as bit at a point its index modulo two. A column
consists of the bits of all contours at one label. In the lattice
picture disjoint Jordan contours separate the monochromatic
components, so equality of columns means membership in the same
component. The parity of a column determines its colour, with odd
parity open because the exterior is closed.

On $A$ represent each anchor by its inner open circuit. Delete
contours wholly inside any one anchor disk. Every representative
has a point in its cluster outside that disk. For its own disk this
uses the path to the outer circuit, and for every other disk the
inner circuit already lies outside. Thus deletion preserves all
separations between representatives and their colours. For every
remaining contour the centre bit agrees with the representative
bit, since a contour separating the centre from the inner circuit
would lie inside that circuit.

\paragraph{Local connections between anchors.}
Allow the outer witness templates to overlap. To account for wiring
on the whole atom, keep also a partition $L_B$ of the anchors.
Choose a square $Q_j\Subset B$ containing the template of anchor
$j$ with room. Join $j$ to $k$ if an open path between their disks
lies in $Q_j$ or in $Q_k$, and take transitive closure. The wired
partition is the join of $L_B$ and the partition of representatives
and sites. Indeed decompose any wired route into ordinary open paths
between successive labels. A path from a disk to an inner site
crosses its attached outer circuit. A path between disks that
leaves both squares crosses both attached outer circuits, so joins
the representatives. The remaining links are included in $L_B$.
Conversely each added link is available with the wiring. This
also covers an anchor lying inside another's outer circuit.

Take the squares parallel to the coordinate axes.
For generic disk and square sizes $L_B$ converges jointly with the
field in $B$ to a function of that field. To see this, vary all
these sizes by a common multiplier in a small open interval, leaving
the centres fixed. Each path event is increasing in the multiplier.
For two strictly ordered multipliers, take an intermediate permitted
grid square between the two versions of $Q_j$. In it use the finite
network tests of \cite[Definitions~6.6--6.8 and Proposition~6.9]{GPSnc}
as in \cite[Appendix~A.1]{Surface}. Choose the grid fine enough
for the clearance from the smaller square, and cover the possible
endpoints in the smaller disks and square by a finite net of
terminals inside the larger disks. At fine mesh a path for the
smaller multiplier gives an edge of this list, and any such edge
gives a path for the larger multiplier. Thus the upper limiting
probability at the smaller size is at most the lower limiting one
at the larger size. At common continuity points the path events
are approximable in mesh probability by these finite tests, using
the desired size for the larger multiplier and increasing the smaller
one towards it. This works simultaneously for the finitely many pairs
and both squares. Fubini along the scaling rays allows generic
anchor radii to be fixed first.
By Lemma~\ref{cut:read} applied to the countable generating quads,
the field in $B$, hence also $L_B$, is known from $\mathcal R$.
Indeed in any joint subsequential limit with the matched loops the
generating bits identify that field and the network approximation
identifies $L_B$ from it.

\paragraph{The singleton cutoff.}
Call a remaining contour a singleton at $i$ if its only nonzero bit
among \emph{all} labels is at the inner site $i$. In the event
$Q_\ve$ require each such contour to have conformal radius at most
$\ve$ on the side containing $i$, measured at $i$. Erase these
singleton coordinates. Require that the partition by equality of the
resulting columns, joined with $L_B$, be exactly $\Pi$, and require
odd parity at each inner site.
The anchor representatives are already open. In the limit the
surrounding test uses nonzero winding, equivalently odd winding by
Jordan approximation. This specifies the test also at pinches.

For fixed generic $\ve>0$ the joint test $A\cap Q_\ve$ passes to
the matched limit. Indeed sufficiently small contours contributing
at a mark surround only that mark and automatically pass the
radius test, and small ones surrounding an anchor centre are
deleted. For the other contours the indices are stable off the
traces. Containment in anchor disks is stable at generic radii,
which may vary with slack between the certified circuits. For a
surrounding contour the radius converges by kernel convergence of
the component of the mark. Compact paths in the limiting component
persist, and each of its boundary points is approached by trace
points. Use Lemma~\ref{cut:read} and choose the continuity levels
jointly on the countable list, including a sequence $M\to\infty$.

Write $S_\Pi$ for the original site event and $\mathbb P_{\delta,M}$
for the mesh law in the round disk. The conversion
\ref{observer:conversion} of Section~\ref{sec:observer} gives
\begin{equation}\label{cut:convert}
 \lim_{\ve\downarrow0}\limsup_{\delta\downarrow0}
 \left|
 \ve^{-md}\mathbb P_{\delta,M}(A\cap Q_\ve)
 -b_{\delta,\ve}^{\,m}
 \frac{\mathbb P_{\delta,M}(A\cap S_\Pi)}{\pi_\delta(1)^m}
 \right|=0 .
\end{equation}
To check its use here, each surviving inner junction has an open
representative within $2\ve$ for small mesh. If there is a singleton,
take a point just outside the outermost such contour near its
closest approach to the mark, using the radius bound. The other
bits are unchanged there, and odd parity gives the open bank.
With no singleton use the site. Each inner representative has a mate
even before joining with $L_B$, since that join cannot repair an
isolated inner label. It therefore needs an arm out of a fixed small
box. Thus the discarded circuit failures have exactly the short-arm
bounds of the conversion proof.
The circuit searches stay away from $B$ and leave $A$ and $L_B$ untouched.
On success both experiments test the same exterior partition of
the circuits and the anchors. The remaining independent wired
experiments give one conversion factor per inner site. In
particular there is no sum over the two possible junction colours.

At common continuity thresholds take a diagonal subsequence in
mesh and then a subsequence of thresholds tending to zero so that
$b_{\delta,\ve}$ has successive limit $b$ with $b$ and $1/b$
bounded by absolute constants. The same choices work at all the
specified arrangements and radii $M$. Pass further so that the
bounded normalised site probabilities converge, and denote by
$G^{(M)}_{A,\Pi}$ their limit multiplied by $\lambda$.
By \eqref{cut:convert} we must divide the limiting cutoff integral
by $b^m$.

\paragraph{The table left after exposure.}
We may reject every singleton on a cycle visiting the exterior of
$\overline V_0$, including a completely exposed loop. For such a
singleton to pass it must come within $\ve$ of its mark. Both banks
then cross from scale $O(\ve)$ out of a fixed small box. This
costs $O(\ve^{2d})$ by the two one-arm bounds and Harris applied
to the increasing and decreasing events. Each other mark still
costs $O(\ve^d)$ in its own box. These estimates apply with slack
in the mesh before taking the limit, since the visiting loop and
its close approach persist in matched approximations and the other
arms are necessary on the original test. The normalised error is
$O(\ve^d)$ at the fixed arrangement.

Use the cycle formula of \cite[\S7.3]{Sphere}. For a directed
chord $e$ let $I_e$ be the mod-two index in the disk after adjoining
the counterclockwise rim arc from its end to its start. In a
visiting cycle replace each chord by the inverse image under $f$ of
the \emph{reverse} of this arc, obtaining a reference circuit $C$.
For an anchor centre $y$ and an inner point $z_i$ the cycle bits are
\begin{equation}\label{cut:offset}
 \operatorname{ind}(C,y),\qquad
 \operatorname{ind}(C,0)+\sum_{e\text{ in the cycle}} I_e(f(z_i))
 \pmod 2 .
\end{equation}
Indeed the difference of the two cycles is the sum of the closed
chords. Contracting in the chart identifies their indices, and
$C$ misses $U$ so its inner index is constant. Completely exposed
loops likewise have constant inner bits. The anchor bits and the
deletions at anchors are known from $\mathcal R$.

We recall why the remaining relevant loops are precisely fillings
in the retained chart. Apply the full removal of Gwynne, Miller
and Qian \cite[v2, Lemma~3.2]{GMQ} to the connected closed exterior
of $V_0$ in the original disk, as in \cite[\S7.2]{Sphere}.
After removing the loops meeting this set the components at
the protected marks are obtained by cutting $W$ with the remaining
chords. A loop in a different pocket has index zero at the marks.
Indeed the inverse component charts extend continuously to the
boundary. For local connectivity one covers the exterior and the
finitely many large traces by finitely many small connected pieces,
attaching the null family of small traces meeting the exterior.
Adding finitely many chords preserves local connectivity. Radially
contract a lifted loop in its source disk and pass to the limit
off the trace. Its index vanishes outside its open source component.
This use of full removal is an almost sure support assertion.
The conditional law throughout is that given the partial
exploration and $\alpha$.

All fillings inside $W$ have zero anchor bits. For each subset
of at least two inner marks record the number of filling loops
surrounding exactly that subset as zero, odd or positive even.
Include the full subset when $m\ge2$. A pair of columns differs
on a group of such loops precisely when the count is positive
and just one mark belongs to the subset. Parity determines the
contribution to colour. Hence \eqref{cut:offset}, $L_B$ and these counts
give the partition and colour test, including rejection of visiting
singletons, as a table $J_{\mathcal R}$ of absolute value at most
one on the entire formal set of reports. Use the same checks on
formal inputs. For $m=1$ every surrounding filling loop is a
singleton. Only the filling singleton cutoffs remain to be imposed.
The table is fixed as the points move in the protected patch.

\paragraph{Intrinsic normalisation.}
Write $\mathcal K_\alpha(J,f(\bm z))$ for the unframed pure disk
function of Section~\ref{sec:kernel} evaluated at the chart images
$f(z_1),\ldots,f(z_m)$ and the angular starts of $\mathcal R$.
The argument by contraction just given
also shows that a mark component of nonzero index for a filling
loop lies entirely inside the open source component. The index is
constant on that mark component, which cannot cross the trace.
Thus $f$ is conformal on the whole domain used for its radius even
in the presence of boundary contacts. The tolerance in the disk is
exactly $\ve |f'(z_i)|$.

Apply Proposition~\ref{kernel:bound} and the intrinsic cutoff limit of \cite[Proposition~6.1,
\S\S6.3 and 6.5]{Sphere} with the triangular inputs of
Section~\ref{sec:kernel}, deterministic multipliers one and scales
$|f'(z_i)|$. The first surrounding radius law
\cite[v4, Proposition~1 and Theorem~1]{SSW} gives the constant
$c_6=-6\cos(4\pi/6)/(8\pi d)$. The resulting expression for the
round-disk site value, including its incoming factor, is
\begin{equation}\label{cut:integral}
 G^{(M)}_{A,\Pi}=
 \lambda \left(\frac{c_6}{b}\right)^m
 \int \id_A
 \left(\prod_{i=1}^m |f'(z_i)|^d\right)
 \mathcal K_\alpha(J_{\mathcal R},f(\bm z))
 \,\dd\mathbb P_M(\mathcal R).
\end{equation}
Here $\mathbb P_M$ includes the actual pairing masses. With $n$
bounded, passage through the integral follows from the real cutoff
bounds for fixed counts, uniform over distinct angular starts.
In fact distortion gives compact positive ranges for the derivatives
and separated images at each fixed real arrangement, since
$U\subset W\subset V_0$. An enlarged smoothed tolerance dominates
the hard cutoff. We next justify removal of the count restriction.

\subsection{Summing the conditional laws}

\begin{lemma}\label{cut:mass}
There is $c>0$ independent of $D$ such that
\begin{equation}\label{cut:tip}
 \mathbb P_M(A,\ n\ge l)
 \le C_D\mathbb P(A)\exp(-cD l^2).
\end{equation}
At a fixed protected real arrangement, the mass on the left
restricted also to $Q_\ve$ has the same bound times
$C(z_1,\ldots,z_m)\ve^{md}$ at small continuity levels.
\end{lemma}

\begin{proof}
Each tip requires a passage across each of the $D$ buffered
annuli. For fixed $l$ the event of at least $l$ tips is contained,
under matching, in the lower limit of the events that the requisite
passages occur in slightly cropped mesh annuli. Indeed the visits
on either side of each cropped band are strict, and different
traversals persist on disjoint parameter intervals, even on a
single loop. As in Section~\ref{sec:kernel}, follow the open banks
in the strips between the trimmed crosscuts. At most two crosscuts
use the same strip. Thus, up to rounding, at least $l/2$ disjoint
open paths cross a further small crop. The quadratic crossing
estimate \cite[\S4.1]{Surface}, applied in each of the independent
fixed-ratio bands, gives the exponential in \eqref{cut:tip}.

The mesh witnesses in those bands are independent of the quad
event in $B$. With the original $Q_\ve$ imposed, the short arms
from scale $2\ve$ required in the disjoint inner boxes cost at most
$C(z_1,\ldots,z_m)\ve^{md}$ in mesh limsup and use sites disjoint
from both previous regions. Take the lower limit of the witnesses
with the convergent quad and cutoff tests and apply Fatou's lemma.
This proves both estimates. In particular the factor $\mathbb P(A)$
comes from independence of local lattice events before the limit.
\end{proof}

The second estimate makes the normalised real cutoff tail tend to
zero as $l\to\infty$, uniformly in small thresholds at each fixed
arrangement. We can therefore take the limit first at bounded count
and then let the count grow in \eqref{cut:integral}. This proves
the integrated identity in the stated successive limits. It
requires no convergence of conditional mesh probabilities at
individual exterior samples.

\begin{proof}[Proof of Proposition~\ref{cut:bound}]
On the late real ray the record, pairing law, offsets and table
in \eqref{cut:integral} are common to the movements of all the
points. The instruction to reject a visiting singleton now uses
only the bits. The chart bounds required for the estimate~\ref{kernel:bound} of
Section~\ref{sec:kernel} hold by distortion, taking the protected
patch sufficiently small after $D$ is fixed. With the incoming
factor and derivatives, the one unit of real smoothing and
continuation there give the bound at $n$ initial tips
\[
 C_D\exp(C_0 n^2+CX)(1+|Y|)^{n/2+4}
\]
on \eqref{cut:domain}. The coefficient $C_0$ is fixed before
choosing $D$. For one mark use the single-mark estimate there,
with the factor $\ep^{-dT}$ and the small complex displacement.
The constants include the bounded normalisation in
\eqref{cut:integral}.

Take $D$ large enough that $a=cD-C_0>0$. Integrating against
\eqref{cut:tip} gives a normally convergent sum. Indeed with
$q=\log(2+|Y|)$,
\[
 -an^2+(n/2+4)q
 \le -an^2/2 + q^2/(8a)+4q .
\]
This gives \eqref{cut:growth} uniformly in $M$. The integral pays
the probability of $A$ once, with the actual weights of the
interior pairings. In particular the estimate also holds when
$\mathbb P(A)=0$.

For the one-site variant centre the cut at the reference position.
Take the displacement small enough to stay in the central
one-mark patch for every chart. The one-mark bound of
Section~\ref{sec:kernel} (see also \cite[Lemma~6.4]{Sphere})
gives the complex extension in both real coordinates with cost
$C_D\exp(C_0 n^2)$, now without an incoming factor. The same
summation applies. The margins and the constants are uniform when
the remaining marks range over compact separated patches outside
the chosen annuli.

Take $M\to\infty$ by normal families. The closed-circuit estimate
identifies the values at the prescribed real parameters with
\eqref{cut:plane}. On dense real lists uniqueness follows by the
one-variable identity theorem in successive variables. In
particular periodicity persists on the twist strip. For a finite
list only interpolation is needed.

Apply the reduction~\ref{observer:reduction} to return to the surface. To see the
role of uniformity, let $H_e(\Pi)$ be a projected weight for a
choice $e$ of anchors. Its conditional averages on finite quad
algebras containing its witness bits have total continuation cost,
apart from the common growth factor, at most
\[
 C\sum_A \mathbb P(A)
    \big|\mathbb E[H_e(\Pi)\mid A]\big|
 \le C\mathbb E|H_e(\Pi)| ,
\]
where null atoms are omitted. Real approximation uses the
independent short arms of the inner labels as in
Section~\ref{sec:observer}. The sum over partitions costs at most
$\Bell(m+p)$ times the maximum weight. The quadratic tail in $p$
for the sum of the maxima absorbs this factor. At bounded $p$ the
countable catalogue tails tend to zero by the same reduction.
Normal families pass the bounds first through the finite
approximations and then through the catalogues, and continuity of
the original scalar identifies it on the whole real patch. This
argument also gives the common bounds for interpolation of limiting
finite lists whenever the observer reduction holds on those lists.

Finally vary one mark at a time, keeping all other coordinates real
and the local frames fixed. The one-site statement gives separate
extensions with common radii and bounds on a small real box. We
spell out why these yield a joint extension, since the observations
used for different sites can differ. Rescale the box to $[-1,1]^k$.
Each coordinate slice extends with a common bound to a fixed
ellipse with foci $\pm1$, by patching along the real interval.
For a product Chebyshev coefficient with multi-index $\mathbf j$,
integrate first in a coordinate of largest index. Shifting that
cosine integral in its strip gives
\[
 |a_{\mathbf j}|\le C\exp(-c\max_i j_i).
\]
These bounds sum on a sufficiently smaller product of ellipses,
since $\sum_i j_i\le k\max_i j_i$. Completeness on the real box
identifies the sum there. Substituting the real analytic position
maps and the incoming factor now gives joint complex neighbourhoods
in depth and twist. Cover the compact initial part of the ray
times the twist circle by finitely many such patches, joining to
\eqref{cut:domain} on real overlaps by uniqueness. Shrinking the
tube and strip gives the stated bounds throughout.
\end{proof}
\section{Recovering disk states by smooth spectral windows}\label{sec:windows}

The finite expansions tell us what to sum. To control the error at a
fixed separation we use the continuation from Section~\ref{sec:cut}.
First we give a scalar inversion argument whose error depends only on
the bounds for that continuation. Then we obtain the same bounds for
every unit functional on a disk orbit. This uniformity will give
convergence in Hilbert norm.

For comparison, Gandolfi \cite[Theorem~14.1 and Sections~14.1--14.4]{Gand}
obtains convergent planar sewing by orthogonalizing successive spans
of root spaces, and explains the additional issue of controlling
sharp cutoffs. Orthogonalization can mix dimensions in the individual
terms. Here we keep the spectral coefficients of the surface pairings
and use a smooth cutoff, differentiated on the logarithmic terms.

\subsection{A uniform inversion criterion}

Write \(z=X+\ii Y\) and \(X_+=\max(X,0)\). For positive
\(\ve,A,B\) and \(0<b<1\), let \(\Omega\) be the union of
\[
 \{\operatorname{dist}(z,[0,\infty))<\ve\}
 \quad\text{and}\quad
 \{X>A+B|Y|^b\}.
\]
We call the second region the horn.

\begin{proposition}\label{windows:inversion}
Suppose \(f\) is holomorphic on \(\Omega\) and satisfies
\begin{equation}\label{windows:majorant}
 |f(z)|\le C\exp\big(C(1+X_++|Y|^b)\big).
\end{equation}
Suppose also that at arbitrarily large strict cutoffs \(P\),
\begin{equation}\label{windows:asymptotic}
 f(t)=\sum_{\Re\rho<P}\sum_{j=0}^{d_\rho}
       c_{\rho j}t^j e^{-\rho t}+O_P(e^{-Pt})
 \qquad(t\to+\infty).
\end{equation}
The terms come from one list, finite below every real cutoff,
with \(\Re\rho\ge0\). A strict cutoff avoids the real parts of the
listed exponents. Then every exponent with a nonzero coefficient
is real. For all sufficiently large integers \(N\), the universal
smooth multipliers of \eqref{windows:multiplier} give
\begin{equation}\label{windows:sum}
 f(t)=\sum_{\rho,j}c_{\rho j}(-\partial_\rho)^j
             [e^{-\rho t}m_N(\rho)]
       +O\big(e^{-cN/\log N}\big).
\end{equation}
On a fixed small complex neighborhood of any compact interval in
\([0,\infty)\), the estimate is uniform for all \(f\) with the same
domain and bound \eqref{windows:majorant}. The constants in
\eqref{windows:asymptotic} may depend arbitrarily on \(f\) and \(P\).
\end{proposition}

\begin{proof}
We first use the growth in the horn to prove reality. Once the
exponents are real, a contour in the horn recovers a finite sum and
approximates \(f\) at large depths. A Taylor expansion then brings
the estimate back to the target interval.

\paragraph{Excluding nonreal exponents.}
We work in the right half-plane by using the map
\[
 Z(w)=A_1+w+D(1+w)^b
\]
with the principal power. Choose \(D\) large, then \(A_1\) large.
The closed half-plane maps into the horn, since
\[
 \Re(1+w)^b\ge\cos(\pi b/2)|1+w|^b,\qquad
 |\Im Z(w)|^b\le |w|^b+D^b|1+w|^{b^2}.
\]
The derivative is bounded with \(\Re Z'\ge1\), so integration on
segments gives injectivity. For each \(R\ge0\) the curve
\(Z(R+\ii\R)\) is a graph over the whole imaginary coordinate,
oriented upward. At fixed height its real coordinate increases with
\(R\) at speed \(|Z'|^2/\Re Z'\ge1\). These curves therefore sweep
the region to the right of \(\Gamma=Z(\ii\R)\).

Suppose \(\rho=q+\ii\beta\) occurs with \(\beta>0\). Choose \(P>q\)
in \eqref{windows:asymptotic}, using the actual polynomial degrees,
and \(h>0\) so small that the numbers \(e^{-h\rho'}\) in this finite
expansion are distinct. Write \(E_hf(z)=f(z+h)\). Apply
\[
 (E_h-e^{-h\rho})^{d_\rho}
 \prod_{\rho'\ne\rho}(E_h-e^{-h\rho'})^{d_{\rho'}+1}
\]
over the expansion to obtain \(H\). Each matching factor takes a
finite difference of the polynomial, and each other factor preserves
its degree. Consequently \(e^{\rho t}H(t)=c_0+O(e^{-\eta t})\)
for \(c_0\ne0\) and \(\eta=P-q>0\). On the horn \(H\) satisfies
\eqref{windows:majorant} with a changed constant.

In the upper right quadrant consider
\[
 e^{\eta w}\big(e^{\rho Z(w)}H(Z(w))-c_0\big).
\]
It is bounded on the real boundary since \(Z(t)\ge t\), and on the
imaginary boundary since \(-\beta\Im Z(\ii y)=-\beta y+O(1+y^b)\)
dominates the sublinear growth there. Its interior growth is at most
exponential in \(|w|\). Thus it is bounded throughout the quadrant.
Indeed one can first multiply by
\(\exp(-\epsilon e^{-3\pi\ii/8}w^{3/2})\), apply the maximum principle
on quarter disks, then let \(\epsilon\downarrow0\).
But on \(w=u+\ii Mu\), for fixed sufficiently large \(M\), the term
\(e^{\rho Z(w)}H(Z(w))\) tends to zero as \(u\to\infty\) by the same
bound, since \(-\beta Mu\) dominates the linear growth in \(u\).
This contradicts boundedness. The lower quadrant treats \(\beta<0\).

\paragraph{A smooth interval.}
We adapt the random intervals of \cite[Section~3]{Products} and
\cite[Section~13.2]{Sphere}. To permit every \(b<1\), use lengths
\(a_k\) proportional to \(1/(k\log^2(k+1))\) for \(k\ge1\),
normalized to sum to one. Let \(V_0\) be the sum of independent
uniforms on \([0,a_k]\). Take independent \(U,V_1,V_2,\ldots\)
with \(U\) distributed as \(V_0-2\) and each \(V_i\), \(i\ge1\),
as \(1+V_0\). Put
\[
 \varphi_n(r)=\mathbb P\{U\le r\le U+V_1+\cdots+V_n\},\qquad
 G(w)=\mathbb E e^{wU},\quad B_0(w)=\mathbb E e^{wV_1}.
\]
Direct integration gives the entire transform
\[
 K_n(w)=\int_{\R}e^{wr}\varphi_n(r)\,\dd r
       =G(w)\frac{B_0(w)^n-1}{w}.
\]
Fix \(b<\gamma<\delta<1\). With \(v=\Re w\) we have
\begin{equation}\label{windows:decay}
 \begin{aligned}
 |G(w)|&\le C_\delta\exp(\max(-v,-2v)-c_\delta |w|^\delta),\\
 |B_0(w)|&\le C_\delta\exp(v+v_+-c_\delta |w|^\delta).
 \end{aligned}
\end{equation}
Indeed the \(k\)-th uniform contributes at most
\(e^{a_kv_+}\min(1,2/(a_k|w|))\), and for large \(|w|\) each of
the first \(\lfloor |w|^\delta\rfloor\) minima is at most \(1/2\).
Fourier inversion with all polynomial weights gives smoothness of
\(\varphi_n\). The intervals increase with \(n\), lie in
\([-2,2n-1]\) and contain \([0,n-2]\) for \(n\ge2\).

\paragraph{Recovering a finite group of coefficients.}
As in \cite[Section~13.4]{Sphere}, integrate against the transform.
Here the contour has a displacement of order \(1+|Y|^b\). We claim
that the entire function
\begin{equation}\label{windows:projection}
 Q_n(s)=\frac1{2\pi\ii}\int_\Gamma f(z)K_n(z-s)\,\dd z
       =\sum_{\rho,j}c_{\rho j}(-\partial_\rho)^j
                          [e^{-s\rho}\varphi_n(\rho)]
\end{equation}
has the indicated finite expansion. The integral converges locally
normally by \eqref{windows:majorant} and \eqref{windows:decay}.

Choose \(P>2n\) and subtract the finite sum in
\eqref{windows:asymptotic}, leaving \(R_P\). In the right half-plane,
\begin{equation}\label{windows:displace}
 |R_P(Z(w))|\le C_P\exp(-P\Re Z(w)+C_P(1+|w|)^\gamma).
\end{equation}
Indeed apply the quadrant argument above on both sides of the real
ray to \(R_P(Z(w))\exp(PZ(w)-(1+w)^\gamma)\).
On the imaginary axis, before damping, the logarithmic growth is at
most \(O_P(1+|w|^b+\log(2+|w|))\), since the exponents are real.
On the real ray use \eqref{windows:asymptotic}.

Move the remainder integral to \(Z(R+\ii\R)\). At large positive
\(\Re z\), for fixed \(n,s\), the kernel is bounded by
\(C_{n,s}\exp((2n-1)\Re z-c|z|^\delta)\).
Since \(|Z(w)|\) is comparable to \(|w|\) at infinity and
\(\delta>\gamma\), the connecting integrals vanish and the displaced
integral tends to zero as \(R\to\infty\). For the finite sum alone,
move back to a vertical line left of \(\Gamma\). The lengths of the
horizontal segments are \(O(1+|Y|^b)\) and their exponential costs
are absorbed by the decay with power \(\delta\). Fourier inversion on
the line gives \(e^{-s\rho}\varphi_n(\rho)\) for \(e^{-\rho z}\),
and multiplication by \(z^j\) acts as \((-\partial_\rho)^j\).
This proves \eqref{windows:projection}.

\paragraph{Uniform bounds on the original contour.}
For \(\sigma=\Re s\ge-1\) and \(|\Im s|\le1\) we have
\begin{equation}\label{windows:estimates}
 \begin{aligned}
 |Q_n(s)|&\le C e^{Cn+2\sigma_+},\\
 |Q_n(s)-f(s)|&\le C e^{2\sigma}(C_0e^{-\sigma})^n
             &&\text{for sufficiently large \(\sigma\)} .
 \end{aligned}
\end{equation}
In fact on \(\Gamma\), by \(\Re z=O(1+|Y|^b)\) and
\eqref{windows:decay},
\[
 |B_0(z-s)|\le C_0e^{-\sigma},\qquad
 |G(z-s)|\le C\exp(2\sigma_+-c|Y|^\delta).
\]
The last decay absorbs the majorant on \(f\). For \(|z-s|<1\),
factor the removable quotient as a geometric sum times
\((B_0(z-s)-1)/(z-s)\), at cost at most \(nC^n\).
This gives the first bound.

For large \(\sigma\), \(s\) lies to the right of \(\Gamma\) at
distance at least one. Split the numerator of \(K_n\). The term
with \(B_0^n\) gives the second bound once we show that the term
with \(-1\) gives \(f(s)\). To close the latter integral to the right,
use \eqref{windows:displace} for \(f\) itself with \(P=0\). Indeed
\(f\) has at most polynomial growth on the real ray by
\eqref{windows:asymptotic} and reality, so the same damping works.
The decay of \(G\) then permits the displacement, and the clockwise
orientation cancels the minus sign at the pole. All bounds that
depend on the asymptotic expansion have now served only to prove
identities. Both estimates in \eqref{windows:estimates} use just
\eqref{windows:majorant} on \(\Gamma\).

\paragraph{Returning to the original separation.}
Follow the Taylor construction of \cite[Sections~13.2 and~13.5]{Sphere}.
For sufficiently large \(N\) put
\[
 L=\lfloor N/\log^2N\rfloor,\qquad b_*=\log\log N,\qquad
 a_*=b_*^{-1/2},\quad u_*=a_* b_*,\quad \alpha=1-e^{-b_*}.
\]
With \((q)_k\) the rising factorial, our multipliers are
\begin{equation}\label{windows:multiplier}
 \begin{aligned}
 p_N(\rho)&=e^{-u_*\rho}\sum_{k=0}^N
                \frac{(a_*\rho)_k}{k!}\alpha^k,\\
 m_N(\rho)&=\varphi_L(\rho)+
               (\varphi_N(\rho)-\varphi_L(\rho))p_N(\rho).
 \end{aligned}
\end{equation}
For \(\rho\ge0\) the full binomial series including the prefactor
sums to one with nonnegative terms. Hence \(0\le m_N\le1\) there.
It equals one on \([0,L-2]\), with all derivatives of positive order zero,
and vanishes from \(2N\) onward.

Set
\[
 s(w)=t+u_*+a_*\log(1-\alpha w),\qquad
 \mathcal T_N f(t)=\sum_{k=0}^N[w^k] f(s(w)).
\]
We have \(s(1)=t\). Acting on \(e^{-\rho t}\), the Taylor operation
multiplies it by \(p_N(\rho)\), and commutes with differentiation
in \(\rho\). By \eqref{windows:projection} the finite sum in
\eqref{windows:sum} therefore equals
\(\mathcal T_N Q_N+(1-\mathcal T_N)Q_L\).
Subtracting \(f\) leaves
\[
 (\mathcal T_N-1)f+(1-\mathcal T_N)Q_L
                 +\mathcal T_N(Q_N-f).
\]
On \(|w|\le r_N=1+1/(2\log N)\), the real part of \(1-\alpha w\)
is at least \(1/(2\log N)\) and its modulus is at most two. Thus
\[
 -a_*\log2\le\Re(s(w)-t)\le u_*+a_*\log2,\qquad
 |\Im(s(w)-t)|\le\pi a_*/2.
\]
For \(t\) in a sufficiently small fixed neighborhood of the target
interval, this keeps \(s(w)\) in the tube even at the left endpoint,
with \(\Re s(w)\ge-1\) and \(|\Im s(w)|\le1\).
Cauchy's tail bound at one costs \(r_N^{-N}/(r_N-1)\).
By \eqref{windows:majorant} and the first bound in
\eqref{windows:estimates}, the first two terms together cost at most
\[
 C\log N\exp(-cN/\log N+CL+Cu_*).
\]
On \(|w|\le1/2\) we have \(s(w)=t+u_*+O(a_*)\), so the second
bound in \eqref{windows:estimates} applies. Taylor summation costs at
most \(2^{N+1}\) there, giving \(\exp(-Nu_*+O(N+u_*))\) for the
last term. Since \(u_*\to\infty\) and \(L=o(N/\log N)\),
this proves \eqref{windows:sum}.
\end{proof}

If only the horn is available, the same conclusion holds on a
sufficiently late ray. Indeed \(f(t+t_0)\) has a tube for large
\(t_0\), and the product rule applied to
\(e^{-\rho t_0}e^{-\rho t}m_N(\rho)\) gives exactly the translated
polynomials with the same multiplier.

\subsection{Twists and the scalar expansion}

Suppose now that \(f\) is also holomorphic and \(2\pi\)-periodic in a twist
\(\theta\) on a strip \(|\Im\theta|<h\), with the common bound
\eqref{windows:majorant}. Assume \eqref{windows:asymptotic} for real
twists, uniformly on the circle, with trigonometric polynomials as
coefficients. Applying Proposition~\ref{windows:inversion} at every
real twist and taking Fourier coefficients eliminates each nonreal
order at every spin.

To control twist derivatives we need the asymptotics on a narrower
strip. For large real \(t\), subtract the expansion at a strict cutoff
\(P_0\). On \(|\Im\theta|\le h/2\) the remainder is bounded by
\(C_{P_0}e^{Ct}\) with \(C\) independent of \(P_0\), since the
subtracted sum grows at most polynomially. On the real circle it
is \(O_{P_0}(e^{-P_0t})\). By three lines on either side and
periodicity the bound on \(|\Im\theta|\le h/4\) is
\(O_{P_0}(e^{(C-P_0)t/2})\).
For any desired strict cutoff \(P\), first take \(P_0>2P+C\),
then discard the intervening finite terms. Proposition~\ref{windows:inversion}
applies uniformly on this smaller strip. Cauchy's inequalities now
give the error for every fixed mixed derivative. Along \(N=2^k\)
the differences of successive finite sums are absolutely summable
after grouping each difference, by summability of the errors.

\begin{proof}[Proof of Theorem~\ref{thm:scalar}]
For large \(T\) use the sphere row with coordinate \(1/w\) at infinity
in \cite[Proposition~4.1]{Surface}, with depth \(T-\log4\).
The gluing reads \(z=e^{-T+\ii\theta}w\), and the \(m\) transported
frames supply \(e^{-mxT}\). Expanding the shifted polynomials gives
precisely the required finite orders in \(T\), uniformly for real
twists. The \hyperref[cut:bound]{continuation estimate} of
Section~\ref{sec:cut} supplies the common tube, twist strip and
\eqref{windows:majorant}. Indeed both \(\log(2+|Y|)\) and its square
are \(O(1+|Y|^b)\) for any fixed \(0<b<1\).
The preceding argument proves the assertion, including the spin-zero
projection by integration.
\end{proof}

\subsection{Uniform tests of the incoming record}

A fixed column tests only one functional. To approximate a vector
in norm we need one error bound for the whole dual unit ball.
We obtain it by testing the records used to define the Hilbert
norm, before taking their limit.

\begin{lemma}\label{windows:orbit}
The realization of Theorem~\ref{flow:realization} can be chosen so that for
each ordinary disk row \(\xi\) of positive offset the orbit
\(S(t)R(\theta)\xi\) extends holomorphically to a domain \(\Omega\)
as above times a twist strip, with \eqref{windows:majorant} in norm.
The domain and bound may depend on the row.
\end{lemma}

\begin{proof}
The first step is to interpolate a finite list of tested records
by a holomorphic function with uniform bounds. This will give
inequalities on the Gram forms even for tests that vary with the mesh.

\paragraph{Planar readings.}
In the construction of Section~\ref{sec:flow} choose planar regions
on the common grid for every ordinary disk row, rounding the marked
sites and extending the grid through the reading bands. Use this
choice every time the same physical row occurs. It leaves the common
collar for gluing to any column unchanged.
At level \(g=(s,\psi)\) the physical similarity for the row at
offset \(a+t\) and angle \(\theta\) has multiplier
\(p=e^{s-a-t+\ii(\psi+\theta)}\).
In units \(e^{s+\ii\psi}\) the bands have log radii
\((d_l,2d_l]\), the marks have positions \(e^{-a-t+\ii\theta}w_i\)
and the incoming factor is \(e^{-mx(a+t)}\), using center arms in
the rescaled units. Indeed the change of frame gives \(|p|^x\)
per mark and the center ratio at fixed \(s\) gives \(e^{-sx}\).
These normalizations agree in the mesh limit. The unmarked case
already gives a constant orbit by gluing and column separation.

Fix a width \(l\) and test the record density \(J_{g,l}\) against
a table of \(L^2\) norm at most one for the band law times counting
measure. Take the test to be zero on rejection. For the outgoing
band configuration \(W'\), let \(G_*(W')\) be its largest absolute
value over the possible records. Then
\(\mathbb E G_*^2\le1\), hence \(\mathbb E G_*\le1\).
The table may change with the mesh. At each mesh we use one table
for a whole finite list of parameter values.

For the late ray place the observed annulus \(B\) and shielding
annulus \(B'\) strictly between the moving marks and radius one.
For variations of one site at fixed offset put both annuli around
that site and keep the other marks in disjoint boxes outside them,
still inside radius one. In the latter argument work in the fixed
rescaled frame, omitting the constant incoming factor.
Write \(I\) for the moving labels, \(D\) for the through-components
of \(B\), and \(P\) for the inner partition on \(I\cup D\).
Condition on \(B\) and sample the exterior through \(W'\), calling
this sample \(\omega\). Let \(R_\omega\) be the resulting partition
on \(D\), including the band \(B\) in this computation. Require
short arms in the boxes of the other marks, an event \(E\), and
divide by the product \(a_0\) of their normalizers.
These arms are necessary even for a mark alone in its shared block,
since it must reach the outgoing band.

\paragraph{Changing the completion.}
For fixed \(B,\omega\) the tested record before the short-arm factor
is a function \(f_\omega(P\vee R_\omega)\) bounded by \(G_*(W')\).
Indeed, attach every outer component, with its mark and frontier
flags, to its contacts in \(D\), retaining also the components
missing \(D\). The join recovers the full connectivity on marks and
outgoing terminals. This determines the verdict and the record.
A merger persists, and a class lost earlier could have disappeared
legally only as a complete private demand. Extend the rule to formal
coarsenings of \(R_\omega\), taking zero for impossible records and
elsewhere. It vanishes on isolated moving labels, which can neither
complete a private demand nor reach the frontier.

Expand \(f_\omega(\lambda)=\sum_{\eta\ge\lambda} b_{\eta,\omega}\)
by the partition inversion of Section~\ref{sec:observer}.
For the independent planar completion let \(Q_0\) be its partition
on \(D\). Use the table
\[
 h_B(\lambda)=\sum_{\eta\ge\lambda}
 \frac{\mathbb E[\id_E b_{\eta,\omega}
                 \id_{\{R_\omega\le\eta\}}\mid B]}
      {a_0\,\mathbb P(Q_0\le\eta\mid B)}.
\]
Averaging \(h_B(P\vee Q_0)\) gives the required normalized test
term by term. For \(k=|I|+|D|\),
\(|b_{\eta,\omega}|\le \Bell(k)k!G_*(W')\).
The avoidance event through \(B'\) required by \(R_\omega\le\eta\)
uses sites disjoint from the other mark boxes and \(W'\).
These last regions are disjoint from each other too. Thus after
taking absolute values we pay only \(\mathbb E G_*\le1\), the
bounded normalized arm cost and the conditional probability of
avoidance. The shielding estimate in
\hyperref[observer:reduction]{the planar reduction} bounds the
denominator probability below by a fixed multiple of that same
probability. Consequently
\[
 \|h_B\|_\infty\le C\Bell(k)^2 k!
\]
uniformly in the test and the width. The table vanishes on isolated
moving labels by triangularity. Indeed joining with \(Q_0\) preserves
such isolation and has positive probability of leaving the partition
unchanged. Descend from the coarsest partitions with that isolation.
The table depends on \(B\) and the fixed data and is common to the
moving arrangements on the list.

Take any convergent subsequence of the finite lists of tested
values. The anchoring and projection in Section~\ref{sec:observer}
apply with exactly the preceding bound and isolation property.
In particular, the Gaussian tail for \(|D|\) absorbs the factor
\(\Bell(k)^2 k!\). For each finite catalogue the projected weights
can be approximated on finite quad algebras. By
\hyperref[observer:conversion]{the singleton conversion} and the
\hyperref[cut:bound]{single-atom bound}, each atom costs at most a
common majorant times its probability. Summing thus charges the
integral of the absolute weights, uniformly in the catalogue.
The truncation and normal family argument of Section~\ref{sec:cut}
gives a holomorphic interpolant of the limiting list with the same
common bound, on the late horn with twist strip or on the patch
of one moving site, respectively. Only the values on that list
have to be matched. We need no limiting interpretation of the
microscopic test itself.

\paragraph{Passing the bound through the forms.}
On either domain let \(\mathcal F\) be the family of holomorphic
functions satisfying the common bound, compact for local uniform
convergence, convex and balanced. For the row \(X(y)\) at real
parameters \(y\), including the frame adjustment just described,
the limiting Gram seminorm satisfies
\begin{equation}\label{windows:finite}
 n_g\Big(\sum_i c_i X(y_i)\Big)
 \le\sup_{f\in\mathcal F}\Big|\sum_i c_i f(y_i)\Big|.
\end{equation}
At one width take a norming test for the combination. The list
values are bounded by the individual row estimates, so a subsequence
realizing the upper limit has a further subsequence with a limiting
list. Interpolation proves the bound at that width. It passes to
the weighted records since \(\sum_l w_l^2\le1\). More explicitly,
for row costs \(D_i\) and record mass bounds \(M_l\), the omitted
squared norm beyond width index \(L\) is at most
\[
 \Big(\sum_i |c_i|D_i\Big)^2\sum_{l>L} w_l^2 M_l .
\]
Every finite collection of width and list conditions can be imposed
on one sufficiently fine common grid. Thus the Gram limit retains
\eqref{windows:finite} for all these parameters simultaneously.

Quotients decrease the bound. The matrix mean comparison in
Section~\ref{sec:flow} preserves it by applying the comparison to
the fixed map from \(\C\) taking one to the indicated combination.
The directed limit and final column quotient therefore give
\eqref{windows:finite} in \(H_0\).
For each functional of norm at most one on \(H_0\), its values
on the list belong to the evaluation image of \(\mathcal F\).
Otherwise finite-dimensional separation of that compact convex
balanced set would contradict \eqref{windows:finite}.
Compactness now gives a simultaneous interpolant on the full real
patch, by the finite intersection property.

The scalar extensions are unique, hence linear in the testing
functional after extension by scaling. The uniform bound and
reflexivity give a vector at each complex parameter. Cauchy's bounds
on each smaller polydisk make the resulting vector power series
norm convergent. This proves strong holomorphy in \(H_0\).

\paragraph{Finite depths and the final norm.}
Write \(\xi_0(a,\theta,\mathbf w)\) for the row in \(H_0\).
Gluing and separation by columns give the identity
\[
 \xi_0(a+t,\theta,\mathbf w)
 =e^{-mxt}\xi_0(a,0,e^{-t+\ii\theta}\mathbf w).
\]
Thus the fixed-offset estimates for one moving site apply to the
finite part of the orbit. They are uniform over compact separated
patches. As in Section~\ref{sec:cut}, test by unit functionals and
expand on a real box in product Chebyshev polynomials. Integration
first in a coordinate of largest degree gives a uniform bound
\(Ce^{-c\max_i j_i}\) on the coefficient of multi-index
\((j_i)\), using the common one-coordinate ellipse. The series
converges on a smaller product of ellipses, giving joint continuation
there. A finite cover gives a tube over bounded depths with a twist
strip, agreeing with the late continuation by uniqueness.

Apply these conclusions at offset \(a/2\). The bounded map from
\(H_0\) into the final space given by the positive shift \(a/2\)
in Section~\ref{sec:flow} takes this orbit to the required orbit at
offset \(a\). This proves the bound without a uniform estimate of
the orbit integral at zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:norm}]
In the realization of Lemma~\ref{windows:orbit}, fix \(h>0\).
By \hyperref[flow:realization]{the spectral decomposition}, removing
the finitely many spectral spaces of \(S(h)\) of modulus
at least \(e^{-Ph}\) leaves spectral radius strictly below that
threshold. Powers of \(S(h)\) and a bounded residual shift give an
\(O_P(e^{-Pt})\) remainder in norm, uniformly for real twists by
unitarity. Splitting the finite spaces by generator and spin,
the vector coefficient of \(t^j e^{-\rho t+\ii\ell\theta}\) is
\[
 \frac{(-N_{\rho\ell})^j}{j!}P_{\rho\ell}\xi .
\]
Apply Proposition~\ref{windows:inversion} at real twists against
every unit functional. Fourier extraction at degree zero gives
\(P_{\rho\ell}\xi=0\) for each nonreal \(\rho\).
The twist argument above now gives the expansion with each
\(t^j e^{-\rho t}\) replaced by
\((-\partial_\rho)^j[e^{-\rho t}m_N(\rho)]\).
Lemma~\ref{windows:orbit} makes the error uniform on the dual unit
ball, including every fixed derivative on smaller neighborhoods.
Taking the supremum proves the norm estimate at every shared count.
The argument uses the analytic bound on each ordinary disk orbit and
gives no operator norm bound for the windows on the full space.
\end{proof}
\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.

\end{document}